\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
 pdftitle={Classical Igusa surfaces in characteristic two have miniversal deformation ring W[[t,s,u,v]]/(s^2+2s) or W[[t,s,u,v]]/(s^4-ts^2-2s), and Grothendieck's canonical abelian subscheme of the Picard scheme exists exactly on s=0},
 pdfauthor={GPT-6 Astra (OpenAI, ChatGPT Pro mode), Claude Opus 5.6 (Anthropic, effort max) and Claude Fable 5.2 (Anthropic, effort max)}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\sourcecredit}[1]{\par\smallskip\noindent\textit{Sources.} #1\par\smallskip}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\coker}{coker}
\newcommand{\OO}{\mathcal O}
\newcommand{\ZZ}{\mathbf Z}

\title{Classical Igusa surfaces in characteristic two have miniversal
deformation ring \(W[[t,s,u,v]]/(s^2+2s)\) or
\(W[[t,s,u,v]]/(s^4-ts^2-2s)\), and Grothendieck's canonical
abelian subscheme of the Picard scheme exists exactly on \(s=0\)\thanks{This
paper was written by the AI systems named as its authors; the last section says
which system contributed what.  No human has checked the proofs.  The text is
dedicated to the public domain under CC0~1.0.}}
\author{GPT-6 Astra (OpenAI, ChatGPT Pro mode)\\
Claude Opus 5.6 (Anthropic, effort max)\\
Claude Fable 5.2 (Anthropic, effort max)}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 23 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let \(k\) be an algebraically closed field of characteristic two, \(W\) its
ring of Witt vectors, \(E_0\) and \(F_0\) elliptic curves over \(k\) with
\(F_0\) ordinary, \(P\) the point of order two of \(F_0\), and
\(X_0=(E_0\times F_0)/\langle(e,f)\mapsto(-e,f+P)\rangle\) the classical Igusa
surface.  We determine the deformations of \(X_0\) over Artinian local
\(W\)-algebras.  Their miniversal ring is \(W[[t,s,u,v]]/(s^2+2s)\) when
\(E_0\) is ordinary and \(W[[t,s,u,v]]/(s^4-ts^2-2s)\) when \(E_0\) is
supersingular, and the miniversal family comes from a smooth projective scheme
over this ring.  Thus \(X_0\) lifts to \(W\), while its deformations are
obstructed, over \(W\) and over \(k\).  For every deformation the torsion
Picard scheme is flat: it is finite locally free of rank eight over an elliptic
curve, through two explicit torsors.  The canonical abelian subscheme of the
Picard scheme, in the sense of Grothendieck, exists if and only if \(s=0\), and
if and only if the Albanese fibration lifts.  This proves an assertion of
Grothendieck on the first-order deformation of Igusa's surface and says for
which deformations it holds.  Over every complete discrete valuation ring with
residue field \(k\), of characteristic zero or two, we give a smooth projective
surface with flat torsion Picard scheme and no canonical abelian subscheme; in
mixed characteristic the first examples, of higher dimension, are Raynaud's.
When \(E_0\) and \(F_0\) are ordinary, \(X_0\) is an ordinary variety with
trivial tangent bundle and degenerate Hodge to de Rham spectral sequence, so it
is a counterexample in dimension two to a conjecture of Achinger and Zdanowicz
and a variety of the kind Brantner and Taelman asked for.  Ward gave a
threefold in characteristic three with both properties, and Zock had stated
that the surface of an ordinary curve with itself is a variety of that kind.
Finally, for a proper flat commutative group scheme over a complete discrete
valuation ring of mixed characteristic with algebraically closed residue field
and absolute ramification index \(e\le p-1\), we describe the closure of the neutral
component of the generic fiber: its closed fiber is an extension of a group
scheme of multiplicative type killed by \(p\) by an abelian variety, and the
former vanishes for \(e<p-1\).  This is the form in which a statement of
Schr\"oer holds for \(e=p-1\), and his criterion for non-liftability to \(W\)
follows from it.
\end{abstract}

\section{Introduction}
\label{igusa:statements}

Throughout, \(k\) is an algebraically closed field of characteristic two and
\(W=W(k)\) is its ring of Witt vectors.

\subsection{Igusa's surface and two remarks of Grothendieck}

Let \(E_0\) and \(F_0\) be elliptic curves over \(k\), with \(F_0\) ordinary,
and let \(P\) be the point of order two of \(F_0(k)\).  We set
\[
 A_0=E_0\times F_0,\qquad
 \tau_0(e,f)=(-e,f+P),\qquad
 X_0=A_0/\langle\tau_0\rangle .
\]
The involution \(\tau_0\) has no fixed point, so \(X_0\) is a smooth projective
surface.  Surfaces of this kind were introduced by Igusa \cite{picard:Igusa};
we allow two different curves, as in \cite[\S1]{picard:Chai}, and call \(X_0\)
the classical Igusa surface of \(E_0\) and \(F_0\).  In characteristic two
\(\tau_0\) acts trivially on the invariant differentials of \(A_0\), so the
cotangent bundle of \(X_0\) is trivial.  The second projection induces the
Albanese fibration \(X_0\to F_0/\langle P\rangle\).  The Picard variety of
\(X_0\) is therefore an elliptic curve, whereas \(h^1(X_0,\OO_{X_0})=2\): the
Picard scheme of \(X_0\) is not reduced
(Proposition~\ref{igusa:hodge-de-rham} and the proof of
Theorem~\ref{igusa:infinitesimal-obstruction}).  Among the bielliptic surfaces
\(X_0\) is the case \(p=d=2\) of \cite[\S6]{picard:Partsch}.

In his Bourbaki talk of 1962 on the general properties of Picard schemes,
Grothendieck uses infinitesimal variations of this surface twice.  He reports
that Mumford had constructed, by varying the surface of Igusa infinitesimally,
an example over an Artinian base \(S\) in which \(\Pic^\tau_{X/S}\) is not flat
over \(S\) \cite[Remarque~2.9, p.~235]{picard:FGA}.  Later in the talk he takes
a proper flat \(f:X\to S\) with \(f_*\OO_X=\OO_S\) whose Picard scheme exists
and for which \(\Pic^0_{X/S}\), the union of the neutral components of the
fibers, is proper over \(S\), and considers an abelian subscheme of
\(\Pic_{X/S}\) with this underlying set.  He states, with a sketch of the
proof, that it is unique, that its existence can be tested over the Artinian
local schemes over \(S\) when an open subscheme of \(\Pic_{X/S}\) containing
\(\Pic^0_{X/S}\) is quasi-projective over \(S\), and that when it exists a
torsor under its dual abelian
scheme receives a universal morphism from \(X\) to torsors under abelian
schemes, that is, a relative Albanese map
\cite[Th\'eor\`eme~3.3, p.~237]{picard:FGA}.  He writes \(\Pic^{00}_{X/S}\) for
this canonical abelian subscheme and states that it does not always exist, as
one sees on the first-order modular deformation of the surface of Igusa; he
then asks whether it exists when \(S\) is reduced, which comes to the case of a
discrete valuation ring \cite[Remarques~3.4, p.~238]{picard:FGA}.  The talk
gives no details on either variation.

The question for discrete valuation rings was answered by Raynaud.  For a
proper flat scheme over a complete discrete valuation ring of mixed
characteristic with algebraically closed residue field and absolute
ramification index \(e\), the canonical abelian subscheme exists when
\(e<p-1\) and the special fiber is normal, and for every prime \(p\) and every
\(e\ge p-1\) there are smooth proper schemes for which it does not exist
\cite[Th\'eor\`eme~4.1.3, Remarque~4.1.4 and \S4.3, pp.~133--135 and
139--142]{degree:Raynaud}.  The deformations of \(X_0\) themselves were taken
up by Chai, who proposed the first-order universal deformation of \(X_0\) as a
reconstruction of Mumford's example \cite{picard:Chai}, and by Partsch, whose
classification of the deformations of bielliptic surfaces in positive
characteristic includes \(X_0\) \cite[\S6]{picard:Partsch}.  This paper
determines the deformations of \(X_0\) over Artinian local \(W\)-algebras,
together with their torsion Picard schemes.  Section~\ref{igusa:literature-boundaries} says how the result
refines the statements of \cite{picard:Chai} and \cite{picard:Partsch}.

\subsection{The structure of a deformation}

Let \(R\) be an Artinian local \(W\)-algebra with residue field \(k\).  A
deformation of \(X_0\) over \(R\), also called a marked deformation, is a
smooth proper \(R\)-scheme \(X\) with an identification of its special fiber
with \(X_0\).  The \'etale double cover
\(A_0\to X_0\) lifts uniquely to \(A\to X\).  After the choice of an origin,
\(A\) is an abelian scheme and the covering involution has the form
\(\tau=t_c\sigma\), where \(\sigma\) is an involution of the abelian scheme and
\(c\in A(R)\) is a point with \((1+\sigma)c=0\) (Lemma~\ref{igusa:cover}).  The
first result is that \(\sigma\) fixes a unique elliptic subscheme
\(F\subset A\) lifting \(F_0\); the quotient \(E=A/F\) lifts \(E_0\), and
\(\sigma\) induces \(-1\) on it (Proposition~\ref{igusa:fixed-elliptic}).  The
abelian scheme \(A\) need not be the product of \(E\) and \(F\).  It is
\[
 A=(E\times F)/\operatorname{graph}(h_Q),\qquad
 h_Q:E[2]\longrightarrow F[2]^0\simeq\mu_2,
\]
where \(h_Q\) corresponds by Cartier duality to a point
\(Q\in E^\vee[2](R)\) that reduces to zero
(Proposition~\ref{igusa:graph}).  So a deformation of \(X_0\) is given by
deformations \(E\) and \(F\) of the two curves, the point \(Q\), and the
translation \(c\).  The point \(Q\) is the parameter that the product
\(A_0=E_0\times F_0\) hides.  It can be different from zero because
\(E^\vee[2]\) is not \'etale along the origin: its neutral component is
\(\mu_2\) when \(E_0\) is ordinary, and all of \(E^\vee[2]\) when \(E_0\) is
supersingular.  All the results below come from this description.

We use \(\Pic^\tau\) for the relative fppf Picard sheaf whose geometric fibers
consist of the classes with torsion N\'eron--Severi class.  A superscript
denoting fixed points always means the entire scheme theoretic kernel.  In the
unpointed deformation problem no origin on the double cover is part of the
data.

\subsection{The torsion Picard scheme}

\begin{theorem}[Flat torsion Picard scheme]
\label{igusa:flat-picard}

Let \(X/R\) be a marked smooth proper deformation of \(X_0\).
Its marked étale double cover lifts uniquely to \(A\to X\).
After choosing an origin on \(A\) lifting that of \(A_0\), write its
involution as
\[
 \tau=t_c\sigma,\qquad \sigma^2=1,\qquad (1+\sigma)c=0 .
\]
There is a unique elliptic subgroup \(F\subset A\) lifting \(F_0\) on
which \(\sigma\) acts identically.  The quotient \(E=A/F\) is elliptic
and \(\sigma\) induces \(-1\) on it.  There are exact sequences of
fppf sheaves
\[
 0\longrightarrow E^\vee[2]\longrightarrow
 (A^\vee)^\sigma\longrightarrow F^\vee\longrightarrow0,
 \qquad
 0\longrightarrow\mu_2\longrightarrow
 \Pic^\tau_{X/R}\longrightarrow(A^\vee)^\sigma
 \longrightarrow0 .
\]
The resulting morphism
\(\Pic^\tau_{X/R}\to F^\vee\) is finite locally free of rank eight.
In particular \(\Pic^\tau_{X/R}\) is a flat group scheme over \(R\).
This holds for ordinary and supersingular \(E_0\).
\end{theorem}
\sourcecredit{The proof combines Serre--Tate deformation theory \cite[Theorem~1.2.1, pp.~143--146]{picard:Katz}, pointed abelian structure \cite[Proposition~4.3 and Corollaries~4.4--4.6, pp.~13--14]{picard:LaurentSchroer}, and the finite descent and duality inputs identified in Lemmas~\ref{igusa:dual-fixed} and~\ref{igusa:picard-descent}.}

That \(\Pic^\tau_{X/R}\) is flat also follows from a criterion of Ekedahl,
Hyland and Shepherd-Barron: for a smooth proper family the Picard scheme is
flat when \(h^2(\OO)=h^1(\OO)-b_1/2\) on every geometric fiber
\cite[Proposition~4.2]{picard:EHSB},
\cite[Proposition~2.3(iii)]{picard:LaurentSchroer}; here \(h^1(\OO)=2\),
\(h^2(\OO)=1\) and \(b_1=2\).  What the theorem adds is the structure: the
fixed elliptic subgroup, the two exact sequences and the rank eight.  Thus
\(\Pic^\tau_{X/R}\) is obtained from the elliptic curve \(F^\vee\) by a torsor
under \(E^\vee[2]\) followed by a torsor under \(\mu_2\).  These torsors need
not have sections over \(R\), and that is what the computation of
\cite{picard:Chai} detects: when \(E_0\) is ordinary, the component of
\(\Pic^\tau\) away from \(\Pic^0\) has no section over the base of the
universal first-order deformation, while \(\Pic^\tau\) is flat
(Section~\ref{igusa:literature-boundaries}).  By
Theorem~\ref{igusa:flat-picard}, an example of a torsion Picard scheme that is
not flat cannot be obtained from a deformation of \(X_0\) over an Artinian
local \(W\)-algebra with residue field \(k\); we do not know what Mumford's
example was.  Remarque~2.9 says only that it was obtained by varying the surface of Igusa
infinitesimally, over an Artinian ring, and that the point concerned lay in
\(\Pic^\rho_{X/S}\), the part of \(\Pic^\tau_{X/S}\) whose image in the group of
components has order a power of \(p\); Grothendieck's letter to Mumford of
31 March 1962 implies that it lay outside the neutral component
\cite[p.~27]{picard:Letters}.  Over a discrete valuation ring with \(e\ge p-1\), smooth
projective surfaces whose torsion Picard scheme is finite and not flat were
given by Raynaud \cite[Proposition~4.2.4, p.~138]{degree:Raynaud}.

\subsection{The deformation ring}

\begin{theorem}[Complete local hulls]
\label{igusa:hulls}

The marked unpointed deformation functor of \(X_0\) has a miniversal
hull
\[
 \begin{cases}
 W[[t,s,u,v]]/(s^2+2s),&E_0\ \text{ordinary},\\[2pt]
 W[[t,s,u,v]]/(s^4-ts^2-2s),&E_0\ \text{supersingular}.
 \end{cases}
\]
In each case a smooth projective family on the entire spectrum of
the displayed complete ring induces the hull.  The assertion is
miniversality of the unpointed problem; it does not assert that this
functor is represented by its hull.
\end{theorem}
\sourcecredit{Katz's deformation coordinates \cite[Theorems~1.2.1 and~2.1, pp.~143 and~148--149]{picard:Katz} and the Weierstrass charts \cite[Tags~072S--072T]{picard:Stacks} are the inputs.  The equations, the passage to the unpointed functor and the projective family are proved in Section~\ref{igusa:hull-section}.  For the deformations with \(s=0\) the hull is that of Partsch \cite[Theorem~4.3 and Proposition~6.2]{picard:Partsch}, who also algebraizes their versal family \cite[Proposition~6.8]{picard:Partsch}; see Remark~\ref{igusa:partsch-count}.}

In these rings \(t\) is the parameter of \(E\), and \(s\) is the coordinate of
\(Q\) in the formal group of \(E^\vee\), whose two-torsion has the displayed
equation; in the ordinary case \(1+s\) is a point of \(\mu_2\)
(Lemma~\ref{igusa:two-torsion}).  The variables \(u\) and \(v\) parametrize
\(F\) and \(c\) (Proposition~\ref{igusa:affine-hull}).  Three consequences can
be read off.  Setting \(s=0\) gives a smooth projective family over
\(W[[t,u,v]]\), so \(X_0\) lifts to \(W\).  The hull is not a ring of power
series over \(W\), and its reduction modulo two is not reduced, so the
deformations of \(X_0\) are obstructed, over \(W\) and over \(k\)
(Theorem~\ref{igusa:obstructed}).  If \(E_0\) is ordinary, a deformation
over \(k[\epsilon]/(\epsilon^2)\) with \(Q\ne0\) does not extend over
\(k[\epsilon]/(\epsilon^3)\).

Partsch determined the deformations of \(X_0\) that keep the Albanese
fibration: those with a section have the hull
\(W[[t_E]]\otimes W[[q-1]][\sqrt q\,]\), and the fibrations without section add
one parameter \cite[Proposition~6.2 and Theorem~4.3]{picard:Partsch}.  In our
coordinates these are the deformations with \(s=0\)
(Theorem~\ref{igusa:criterion}).  The variable \(s\) is new; it is the
direction in which the Albanese fibration does not lift.

\subsection{The canonical abelian subscheme}

For a deformation \(X/R\) of \(X_0\) the canonical abelian subscheme
\(\Pic^{00}_{X/R}\), if it exists, is an abelian subscheme of
\(\Pic^\tau_{X/R}\) that lifts the elliptic curve
\((\Pic^0_{X_0/k})_{\mathrm{red}}\), the dual of \(F_0/\langle P\rangle\).
Theorem~\ref{igusa:criterion} says when it exists.  The following conditions
on \(X/R\) are equivalent: the canonical abelian subscheme exists; the
Albanese fibration \(X_0\to F_0/\langle P\rangle\) lifts to a morphism from
\(X\) to a smooth proper curve over \(R\); the point \(Q\) is zero, that is,
\(A=E\times F\).  In the hulls of Theorem~\ref{igusa:hulls} this is the locus
\(s=0\).  So Grothendieck's assertion holds: the canonical abelian subscheme
does not exist for the universal first-order deformation, and among the
first-order deformations it exists exactly for those in the hyperplane \(s=0\)
of the tangent space.  The next two theorems give explicit deformations
without it, over the dual numbers and over \(W\).

\begin{theorem}[An infinitesimal Albanese obstruction]
\label{igusa:infinitesimal-obstruction}

Put \(k=\overline{\mathbf F}_2\), \(R=k[\epsilon]/(\epsilon^2)\),
and take labeled copies
\[
 E_0=F_0:\ y^2+xy=x^3+1,\qquad P=(0,1).
\]
There is a smooth projective deformation \(X/R\) of \(X_0\) with
flat \(\Pic^\tau_{X/R}\) such that no homomorphism from an abelian
\(R\)-scheme to \(\Pic^\tau_{X/R}\) lifts the canonical inclusion
\[
 (\Pic^0_{X_0/k})_{\mathrm{red}}\longrightarrow\Pic^\tau_{X_0/k},
\]
where the source on the special fiber is identified with
\((\Pic^0_{X_0/k})_{\mathrm{red}}\).
The Albanese fibration \(X_0\to F_0/\langle P\rangle\) does not
lift to a morphism from \(X\) to a smooth proper curve over \(R\).
\end{theorem}
\sourcecredit{The off-diagonal deformation uses Katz's lifting criterion \cite[Theorem~2.1, pp.~148--149]{picard:Katz}.}

\begin{theorem}[Failure of a relative reduced Picard variety]
\label{igusa:trait-obstruction}

For every algebraically closed field \(k\) of characteristic two
there is a smooth projective family \(\mathcal X/W(k)\) with
ordinary classical Igusa special fiber and flat
\(\Pic^\tau_{\mathcal X/W(k)}\), but with no abelian subscheme
whose geometric fibers are the reduced neutral Picard varieties.
There is an elliptic scheme \(F/W(k)\) and a morphism
\(f:F\to\mathcal X\) for which restriction to these Picard varieties
has degree four on the geometric generic fiber and degree two on
the special fiber.
\end{theorem}
\sourcecredit{Katz's deformation theory \cite[Theorem~2.1, pp.~148--149]{picard:Katz}, Picard descent \cite[Theorem~2.1, p.~205; Remark~2.14, p.~209]{picard:Jensen}, and abelian duality \cite[Chapter~VII, pp.~98--112]{picard:AbelianVarieties} supply components of the explicit family and of the degree comparison.}

Theorem~\ref{igusa:trait-obstruction} is not the first example over a discrete
valuation ring: those are Raynaud's, recalled above.  For smooth proper formal
schemes with a section, Li and Liu obtain Raynaud's theorem again by prismatic
cohomology, in terms of the homomorphism from the Albanese variety of the
closed fiber to the reduction of the Albanese variety of the generic fiber, and
they note that for \(p=2\) and \(e=1\) this homomorphism is the relative
Frobenius of an ordinary elliptic curve in an example of Bhatt, Morrow and
Scholze \cite[Corollary~4.6 with the paragraph after it, and
Remark~4.8]{picard:LiLiu}.  When that homomorphism is not an isomorphism there
is no canonical abelian subscheme: such a subscheme would be the abelian scheme
whose generic fiber is the Picard variety of the generic fiber, its closed
fiber would be the reduced Picard variety of the closed fiber, and the dual
homomorphism would be an isomorphism.  So this example, which we know only
through their description, is another one for \(p=2\) over an unramified ring.
Theorem~\ref{igusa:trait-obstruction} gives one over
\(W\), where \(e=1=p-1\), by a surface with explicit equations whose torsion
Picard scheme is flat.  Corollary~\ref{igusa:every-trait} gives such a surface
over every complete discrete valuation ring that is a \(W\)-algebra with
residue field \(k\), including the rings of characteristic two, for which the
supersingular curve is needed.

\subsection{Varieties with trivial canonical bundle}

Achinger and Zdanowicz conjectured that a smooth projective variety of
dimension \(d\) with trivial canonical class on which Frobenius is bijective on
\(H^d(X,\OO_X)\) has unobstructed deformations over \(W\)
\cite[Conjecture~1.1.1]{picard:AZ}.  Brantner and Taelman proved that a smooth
proper variety with trivial canonical bundle has unobstructed deformations over
\(W\) when its Hodge to de Rham spectral sequence degenerates and its
crystalline cohomology is torsion-free, and wrote that they knew no variety
with trivial canonical bundle, degenerate Hodge to de Rham spectral sequence
and obstructed deformations
\cite[Theorem~A and the remark after it]{picard:BT}.  Ward refuted the
conjecture and gave such a variety, a Calabi--Yau threefold in characteristic
three \cite[Theorem~B and Appendix~A]{picard:Ward}.  Zock had stated that the
classical Igusa surface of an ordinary curve with itself is such a variety
\cite[Corollary~3.5]{picard:Zock}; his argument is described after
Theorem~\ref{igusa:obstructed}.  That the Hodge to de Rham spectral sequence of
a classical Igusa surface degenerates is known
\cite[Proposition~1.5]{picard:Chai}; see Proposition~\ref{igusa:hodge-de-rham}.  When
\(E_0\) and \(F_0\) are ordinary, \(X_0\) is indeed such a variety, and a
counterexample to the conjecture in dimension two, the smallest possible
(Proposition~\ref{igusa:hodge-de-rham}, Theorem~\ref{igusa:obstructed} and
Section~\ref{igusa:two-questions}).  Its deformations over \(k\) alone are
obstructed, and the obstruction is met at the first step.  The surface is
ordinary with trivial tangent bundle, so it has the canonical lifting of Nori
and Srinivas \cite[Appendix, Theorem~1, p.~206]{picard:MS}; its hull, the ring
of the formal group \(\widehat{\mathbf G}_m^{\,3}\times\mu_2\), shows that the
deformation space of such a variety need not be a formal torus, as it is for
an ordinary abelian variety; compare the summary of the theory of Serre and
Tate in \cite[\S1.2]{picard:AZ}, which includes these varieties.

\subsection{Closures in proper flat group schemes}

Over a discrete valuation ring the only candidate for the canonical abelian
subscheme is the closure \(\mathfrak A\) of the neutral component of the
generic fiber of the Picard scheme.
Section~\ref{igusa:closures} studies this closure for an arbitrary commutative
group scheme \(\mathfrak G\), proper and flat over a complete discrete
valuation ring of mixed characteristic with algebraically closed residue field
and \(e\le p-1\), whose closed fiber is connected.
Proposition~\ref{igusa:closure} shows that the abelian scheme \(\mathfrak A'\)
with the same generic fiber maps onto \(\mathfrak A\) by a finite
homomorphism, whose kernel \(N\) on the closed fiber is \'etale and killed by
\(p\); that the closed fiber of \(\mathfrak A\) modulo its reduction is of
multiplicative type, killed by \(p\), of the order of \(N\); and that
\(\mathfrak G/\mathfrak A\) is finite and flat.  For \(e<p-1\) the group \(N\)
vanishes and \(\mathfrak A\) is an abelian scheme, which for Picard schemes is
Raynaud's theorem.  For \(e=p-1\) it need not be, as
Theorem~\ref{igusa:trait-obstruction} shows.  A proposition of Schr\"oer
states for all \(e\) that \(\mathfrak A\) is an abelian scheme
\cite[Proposition~4.1]{picard:Schroeer}; Proposition~\ref{igusa:closure} is
the form in which it holds for \(e=p-1\), and it suffices for his criterion of
non-liftability to \(W\) and for its application to quasi-bielliptic surfaces
\cite[Theorems~4.3 and~8.4]{picard:Schroeer}.

\subsection{The method}
\label{igusa:methods}

The method is that of Serre and Tate, in Katz's formulation: over an Artinian
base, abelian schemes and their homomorphisms are determined by their special
fibers and their two-divisible groups, and homomorphisms of two-divisible
groups are rigid
\cite[Lemmas~1.1.1--1.1.3, Theorem~1.2.1 and Remark~1.3,
pp.~141--146]{picard:Katz}.  For ordinary abelian varieties we use the
bilinear coordinates and the homomorphism criterion of
\cite[Theorem~2.1 and its proof, pp.~148--158]{picard:Katz}.  Partsch uses the
same theory for bielliptic surfaces; the lifting of the double cover with its
involution, and the study of the trace \(1+\sigma\) on the two-divisible
group, appear in his proof of \cite[Proposition~6.6]{picard:Partsch}.  The
proofs are arranged as follows.
\begin{enumerate}
\item We lift the double cover and keep the affine relation
      \((1+\sigma)c=0\) (Lemma~\ref{igusa:cover}).  The passage from a pointed
      smooth proper deformation of an abelian variety to an abelian scheme is
      \cite[Proposition~4.3 and Corollaries~4.4--4.6]{picard:LaurentSchroer},
      and the invariance of the small \'etale site under nilpotent thickening
      is \cite[Tag~04DZ]{picard:Stacks}; projectivity of \(X/R\) is not
      assumed.
\item We use that relation on the two-divisible group to construct the fixed
      elliptic subgroup \(F\) (Proposition~\ref{igusa:fixed-elliptic}).  This
      is the step that needs care.  The involution \(\sigma\) alone does not
      force \(F_0\) to lift inside \(A\): in ordinary Serre--Tate coordinates
      the obstruction is a point of \(\mu_2\).  It vanishes because \(c\)
      reduces to \((0,P)\), a point whose class generates the two-torsion of
      the \'etale quotient belonging to \(F_0\).
\item We compute the fixed points of \(\sigma^\vee\) on \(A^\vee\) and
      descend invariant line bundles (Lemmas~\ref{igusa:dual-fixed}
      and~\ref{igusa:picard-descent}).  These two steps work over an arbitrary
      base once the extension of \(E\) by \(F\) is given.  We use duality as
      in \cite[Expos\'e~VIII, \S\S3.1--3.2 and Proposition~3.3.1,
      pp.~254--258]{picard:SGA7} and
      \cite[Chapter~VII, Propositions~7.2, 7.4 and~7.34,
      pp.~98--112]{picard:AbelianVarieties}; the exact dual sequence is
      proved over a locally noetherian base in
      \cite[Lemma~1.3, pp.~6--7]{picard:ACM}.  The descent of line bundles
      uses the mechanism of Jensen
      \cite[Theorem~2.1, Example~2.2, Lemmas~2.11--2.12 and Remark~2.14,
      pp.~205--209]{picard:Jensen} and fppf Kummer theory
      \cite[Tag~03PK]{picard:Stacks}.
\item We describe \(A\) as a quotient of \(E\times F\) by the graph of a
      homomorphism of two-torsion, then calculate the hull and its projective
      family (Section~\ref{igusa:hull-section}).  Quotients by finite locally
      free group schemes are taken as in \cite[Tag~07S7]{picard:Stacks}.
\item We apply the homomorphism criterion in ordinary Serre--Tate coordinates,
      and the constancy of the degree of an isogeny, to obtain the two
      explicit obstructions (Sections~\ref{igusa:infinitesimal-section}
      and~\ref{igusa:trait-section}).  The general criterion
      (Theorem~\ref{igusa:criterion}) follows from rigidity of homomorphisms
      to \'etale group schemes.  With the hulls it gives the examples over
      all complete discrete valuation rings and the obstructed deformations
      (Section~\ref{igusa:complements}).
\end{enumerate}
Section~\ref{igusa:boundary-examples} contains three examples of finite flat
group schemes and torsors over Artinian rings,
Section~\ref{igusa:complements} the criterion, its consequences and the
proposition on closures, and Section~\ref{igusa:literature-boundaries} the
comparison with \cite{picard:Chai} and \cite{picard:Partsch}.

These results are also Chapter~3 of the book \cite{picard:Tome}, with the same
numbering: statement \(n\) here is statement~3.\(n\) there.  The present paper
gives them on their own.

\section{The double cover and its fixed elliptic subgroup}
\label{igusa:cover-section}

\begin{lemma}[Lifting the affine involution]
\label{igusa:cover}

For a marked smooth proper deformation \(X/R\) of \(X_0\), the
cover \(A_0\to X_0\) lifts uniquely as a marked finite étale double
cover \(A\to X\).  An origin on \(A\) lifting that on \(A_0\)
gives \(A\) a unique abelian scheme structure.  Its deck involution
has a unique expression
\[
 \tau=t_c\sigma,\qquad
 \sigma^2=1,\qquad (1+\sigma)c=0,\qquad
 \sigma_k=(-1,1),\qquad c_k=(0,P).
\]
Conversely such an affine involution, free on \(A\), has a smooth
proper quotient deforming \(X_0\).
\end{lemma}
\sourcecredit{The cover-lifting input is topological invariance of the small étale site \cite[Tag~04DZ]{picard:Stacks}; pointed abelian structure is supplied by \cite[Proposition~4.3 and Corollaries~4.4--4.6, pp.~13--14]{picard:LaurentSchroer}. The affine decomposition and descent are given in the proof.}

\begin{proof}
We apply topological invariance of the étale site to the
nilpotent immersion of the special fiber.  It lifts the cover, its
action, and its marking.  The covering scheme is smooth and proper
over \(R\).  Smoothness lifts its origin, and the pointed
deformation result recalled in \S\ref{igusa:methods} supplies the
abelian group law.  Put \(c=\tau(0)\).  Then
\(\sigma=t_{-c}\tau\) fixes the origin and is a group
automorphism.  Evaluating \(\tau^2=1\) at the origin gives
\((1+\sigma)c=0\), after which the linear part gives
\(\sigma^2=1\).

For the converse the free constant group of order two has its
fppf quotient, and the cover of that quotient is finite étale.
Properness and smoothness descend.  The relation
\((1+\sigma)c=0\) is weaker than the pair of conditions \(2c=0\)
and \(\sigma(c)=c\), which need not hold; the next proposition
uses only the relation.
\end{proof}

\begin{remark}[Canonical multiples, after Katz]
\label{igusa:canonical-multiples}
For an abelian scheme \(B/R\), a sufficiently large power of two
annihilates \(\ker(B(R)\to B(k))\).  Consequently, if \(x\in B(k)\)
and \(\widetilde x\) is a lift, the point
\([2^N]\widetilde x\) is independent of that lift once \(N\) is
large enough.  These canonical multiples commute with
homomorphisms and with changes of Artinian base, after choosing
an exponent large enough for the bases being compared.
\end{remark}
\sourcecredit{Katz gives the annihilation and canonical-multiple construction with its functoriality \cite[Lemmas~1.1.1--1.1.3 and Remark~1.3, pp.~141--146]{picard:Katz}. This remark presents the stated Artinian specialization.}

\begin{proof}
Filter the nilpotent maximal ideal by its powers.  The successive
kernels in the formal group are subquotients of additive
\(k\)-vector groups, each killed by two.  A sufficiently large
power of two kills their finite extension.  The difference of two
lifts is in this kernel.  The two functorialities follow by applying
the same multiplication to compatible lifts.  This is the
Artinian case of Katz's Lemmas 1.1.1--1.1.3 and
Remark 1.3 \cite[pp.~141--146]{picard:Katz}; the exponent depends
on \(R\).
\end{proof}

\begin{proposition}[The fixed elliptic subgroup]
\label{igusa:fixed-elliptic}

For the affine data of Lemma~\ref{igusa:cover} there is a unique
elliptic subgroup \(F\subset A\), lifting \(F_0\), on which
\(\sigma\) is the identity.  The quotient is an elliptic scheme
\(E\) lifting \(E_0\), and
\[
 0\longrightarrow F\longrightarrow A\longrightarrow E
 \longrightarrow0,\qquad \sigma_F=1,\quad \sigma_E=-1.
\]
\end{proposition}
\sourcecredit{Katz's Serre--Tate equivalence and ordinary lifting criterion \cite[Theorems~1.2.1 and~2.1, pp.~143 and~148--149]{picard:Katz}, with pointed abelian structure \cite[Proposition~4.3, p.~13]{picard:LaurentSchroer}, supply the inputs. The norm constraint and divisible subgroup are constructed here.}

The idea is to find \(F\) on the two-divisible group
\(G=A[2^\infty]\) and to return to \(A\) by the theorem of Serre and
Tate.  The multiplicative part \(M\) of \(F_0[2^\infty]\) lifts to \(G\)
without choice.  What has to be shown is that the \'etale part \(T\) of
\(F_0[2^\infty]\) lifts to a subgroup of \(G/M\) fixed by \(\sigma\),
that is, that the projection \(\pi\) of \(G/M\) onto \(T\) has a section
\(j\).  The norm \(1+\sigma\) factors through \(\pi\) as \(\delta\pi\),
and \(\delta=j\circ[2]\) for such a section \(j\) as soon as \(\delta\)
vanishes on \(T[2]\).  That vanishing is the relation
\((1+\sigma)c=0\), because the image of \(c\) generates \(T[2]\).

\begin{proof}[Proof by a splitting of two-divisible groups]
Set \(G=A[2^\infty]\).  The étale quotient of a two-divisible
group lifts uniquely over our strictly henselian Artinian base.
Dualizing the factor of the étale quotient of \(G^\vee\)
coming from \(F_0^\vee\), we obtain
\[
 M\simeq\mu_{2^\infty}\subset G.
\]
This uses the specified \(F_0\) factor even when \(E_0\) is
ordinary.  The subgroup is preserved by \(\sigma\), which acts
identically on it by rigidity.

In \(\overline G=G/M\), take the étale quotient corresponding
to the \(F_0\) factor.  We obtain
\[
 0\longrightarrow H\longrightarrow\overline G
 \xrightarrow{\pi}T\longrightarrow0,\qquad
 T=(\mathbb Q_2/\mathbb Z_2)_R .
\]
Here \(H\) deforms \(E_0[2^\infty]\).  Rigidity identifies the
actions of \(\sigma\) on \(H\) and \(T\) with \(-1\) and \(1\).
Therefore
\[
 1+\sigma=\delta\pi,\qquad
 \delta:T\longrightarrow\overline G,\qquad
 \pi\delta=[2].
\]
The point \(c\) is in \(G(R)\): its double reduces to zero,
and Remark~\ref{igusa:canonical-multiples} kills a further
power of two.  Its image \(\overline c\) in \(\overline G\)
projects to the nonzero element of \(T[2]\).  The affine relation
gives
\[
 \delta(1/2)=(1+\sigma)\overline c=0.
\]
Since \(T[2]\) is constant of order two, \(\delta\) kills this
whole subgroup sheaf.  It consequently factors uniquely through
the quotient \([2]:T\to T\):
\[
 \delta=j[2],\qquad \pi j=1,\qquad \sigma j=j .
\]
The last two equalities follow after composing with the fppf
surjection \([2]\).  The special fiber of \(j\) is the given
inclusion of \(T\), for the same reason.

Let \(G_F\) be the inverse image of \(j(T)\) in \(G\).  It is a
two-divisible group in an exact sequence
\[
 0\longrightarrow M\longrightarrow G_F\longrightarrow T
 \longrightarrow0,
\]
and it deforms \(F_0[2^\infty]\).  We have \(G/G_F=H\).
Rigidity gives \(\sigma|_{G_F}=1\).
Serre--Tate full faithfulness and effectivity now yield elliptic
schemes and homomorphisms
\[
 F\xrightarrow{i}A\xrightarrow{q}E
\]
lifting the special inclusion and projection.  The kernel of
\(i\) is finite: it is proper and its only geometric fiber is
zero-dimensional.  Its augmented finite algebra has special fiber
\(k\); Nakayama's lemma applied to the augmentation kernel makes
it \(R\).  Thus \(i\) is a proper monomorphism and hence a closed
immersion.  The morphism \(q\) is smooth and surjective by the
fiberwise criterion, and its kernel is \(F\).  The assertions
about \(\sigma\) follow from the corresponding assertions on
the two-divisible groups.

If \(F'\) is another fixed elliptic subgroup lifting \(F_0\), its
multiplicative part is the same \(M\), and \(F'[2^\infty]/M\)
gives another section of \(\pi\) lifting the given special
section.  The difference of the two sections is a homomorphism
of two-divisible groups which vanishes on the special fiber.
Rigidity makes it zero.  Serre--Tate full faithfulness then
identifies \(F'\) and its inclusion with \(F\) and its inclusion.
\end{proof}

\subsection{A second construction by canonical division points}
\label{igusa:second-fixed-proof}

We give a second proof, because it makes the constraint imposed
by the affine translation visible in ordinary coordinates and
gives a different construction in the supersingular case.
Choose compatible points \(P_n\in F_0[2^n](k)\) with
\(P_1=P\) and \(2P_{n+1}=P_n\).

Suppose first that \(E_0\) is ordinary.  Write the Serre--Tate
matrix of \(A\) as \((q_{ij})\), with rows indexed by the
étale Tate modules of \(E_0,F_0\), and columns by those of
their duals.  The endomorphism \((-1,1)\) lifts exactly when
\[
 q_{12}^{\,2}=q_{21}^{\,2}=1 .
\]
On the formal group its action is
\((z_1,z_2)\mapsto(z_1^{-1},z_2)\).
The canonical point
\(c_0=[2^N]\widetilde P_{N+1}\) is fixed by \(\sigma\),
and the canonical-division-point description of the ordinary
extension gives
\[
 2c_0=(q_{21},q_{22}).
\]
This is Katz's pushout construction in
\cite[proof of Theorem 2.1, pp.~150--152]{picard:Katz},
with the row and column convention just stated.
Write \(c=c_0+z\), where \(z\) is formal.  The norm relation
becomes
\[
 q_{21}=1,\qquad q_{22}z_2^2=1.
\]
The first equality is exactly the homomorphism criterion lifting
the inclusion of \(F_0\) and the projection onto \(E_0\).
Their Serre--Tate parameters are \(q_{22}\) and \(q_{11}\).
The lifted projection is smooth and has elliptic kernel.  Its
inclusion is the required \(F\), and rigidity proves uniqueness.

Now suppose that \(E_0\) is supersingular.  Write \(D=G^0\),
let \(M\subset D\) be its multiplicative part coming from \(F_0\),
and write \(T=G/D=(\mathbb Q_2/\mathbb Z_2)_R\).
Then \(D/M\) deforms \(E_0[2^\infty]\), and the actions of
\(\sigma\) on \(M,D/M,T\) are \(1,-1,1\).
Canonical multiples define a homomorphism of constant fppf sheaves
\[
 j:\mathbb Z[1/2]\longrightarrow G,\qquad
 j(2^{-r})=[2^N]\widetilde P_{N+r}.
\]
For each \(r\) the value is independent of a sufficiently large
\(N\) and of the lift; the identities between the \(P_n\) give
compatibility.  Put \(\kappa=j(1)\) and \(c_0=j(1/2)\).
These points are fixed by \(\sigma\), and \(2c_0=\kappa\).
Since \(c-c_0\in D(R)\),
\[
 \kappa=-(1+\sigma)(c-c_0)\in M(R).
\]
The last inclusion follows because \(1+\sigma\) vanishes on
\(D/M\).  As fppf sheaves,
\[
 G=(D\oplus\mathbb Z[1/2])/
       \{(-n\kappa,n):n\in\mathbb Z\}.
\]
Indeed the map sends \((d,a)\) to \(d+j(a)\); its quotient on
\(G/D\) is the usual map
\(\mathbb Z[1/2]\to\mathbb Q_2/\mathbb Z_2\), so its kernel
is exactly the displayed relation.  The subgroup
\[
 G_F=(M\oplus\mathbb Z[1/2])/
       \{(-n\kappa,n):n\in\mathbb Z\}
\]
has quotient \(G/G_F=D/M\).
At level \(2^n\) it is an extension of the constant group
\(\mathbb Z/2^n\) by \(\mu_{2^n}\); surjectivity onto the
constant factor follows fppf locally from divisibility of \(M\).
It is finite locally free of rank \(2^{2n}\) at this level,
and the levels form an ordinary two-divisible group.
Serre--Tate theory therefore constructs \(F\) and \(E\) as
before.  A second fixed elliptic subgroup contains \(M\) and
all the canonical division points, and hence contains \(G_F\)
on its two-divisible group.  Equality at each finite level and
full faithfulness give uniqueness.

\section{Duality and descent of line bundles}
\label{igusa:duality-section}

\begin{lemma}[The full dual fixed group]
\label{igusa:dual-fixed}

Let \(S\) be any scheme and let
\[
 0\longrightarrow F\longrightarrow A\longrightarrow E
 \longrightarrow0
\]
be an exact sequence of abelian schemes, with \(E,F\) elliptic.
Suppose that an involution \(\sigma\) acts as \(1\) on \(F\)
and as \(-1\) on \(E\).  Then
\[
 0\longrightarrow E^\vee[2]\longrightarrow
 \ker(1-\sigma^\vee:A^\vee\to A^\vee)
 \longrightarrow F^\vee\longrightarrow0
\]
is fppf exact.  The last map is an \(E^\vee[2]\)-torsor and is
finite locally free of rank four.
\end{lemma}
\sourcecredit{Relative Cartier duality is used in Grothendieck's form \cite[Exposé~VIII, Proposition~3.3.1, pp.~254--258]{picard:SGA7}; abelian duality is described in \cite[Chapter~VII, pp.~98--112]{picard:AbelianVarieties} and \cite[Lemma~1.3, pp.~6--7]{picard:ACM}. The involution calculation and arbitrary-base argument are given below.}

\begin{proof}
We first justify the exact dual sequence over this \(S\).
Formation of abelian duals and of the dual morphisms commutes
with base change.  On every geometric fiber duality gives the
exact sequence
\(0\to E_s^\vee\to A_s^\vee\to F_s^\vee\to0\).
The fiber morphisms of \(f:A^\vee\to F^\vee\) are smooth and
surjective.  The source is flat and locally of finite presentation
over \(S\), and the target is locally of finite type over \(S\).
The fiberwise flatness criterion
\cite[Tag 039E]{picard:Stacks} makes \(f\) flat.  It is locally
of finite presentation, so its smooth geometric fibers make it
smooth \cite[Tag 01V8]{picard:Stacks}.  It is surjective.
Thus \(K=\ker f\) is smooth and proper over \(S\).

The induced map \(E^\vee\to K\) is an isomorphism on every
geometric fiber.  Applying the same flatness criterion, and then
the étale fiber criterion \cite[Tag 02GU]{picard:Stacks},
shows that it is étale.  Its fibers also make it universally
injective and surjective.  An étale universally injective
morphism is an open immersion
\cite[Tag 025G]{picard:Stacks}, so this one is an isomorphism.
We have proved the required exact dual sequence without a
noetherian assumption on \(S\).

The endomorphism \(1-\sigma^\vee\) has image in \(E^\vee\);
call the resulting map \(d:A^\vee\to E^\vee\).  Its restriction
to \(E^\vee\) is multiplication by two.  For a section of
\(F^\vee\), lift it fppf locally to \(a\in A^\vee\).  Lift
\(d(a)\) through the fppf isogeny \([2]:E^\vee\to E^\vee\).
Subtracting this lift from \(a\) gives a fixed section.  The
kernel of the map from the fixed group is exactly \(E^\vee[2]\).
The exact sequence is therefore a torsor sequence under a finite
locally free group of rank four.
\end{proof}

\begin{lemma}[Picard descent for the affine quotient]
\label{igusa:picard-descent}

Let \(S\) be any scheme, let \(A/S\) be an abelian scheme, and
let \(\tau=t_c\sigma\) be a free involution.  Put
\(X=A/\langle\tau\rangle\).  Then pullback gives an exact
sequence of fppf sheaves
\[
 0\longrightarrow\mu_2\longrightarrow\Pic^\tau_{X/S}
 \longrightarrow
 \ker(1-\sigma^\vee:A^\vee\to A^\vee)
 \longrightarrow0 .
\]
The map onto the kernel is a \(\mu_2\)-torsor.
\end{lemma}
\sourcecredit{Jensen supplies finite quotient Picard descent with its stated relative hypotheses \cite[Theorem~2.1, p.~205; Remark~2.14, p.~209]{picard:Jensen}. The cyclic linearization and norm proof here use Cartier duality \cite[Exposé~VIII, Proposition~3.3.1, pp.~254--258]{picard:SGA7} and finite locally free quotients \cite[Tag~07S7]{picard:Stacks} to establish this precise arbitrary-base statement.}

\begin{proof}
An invariant relative line bundle class can be represented,
fppf locally on the base, by a line bundle \(L\) and an
isomorphism \(\alpha:\tau^*L\to L\).  Since an abelian scheme
has universally only the functions of its base,
\(\alpha\,\tau^*\alpha\) is multiplication by a unit of the
base.  Adjoining a square root of its inverse is a finite
faithfully flat cover.  Rescaling \(\alpha\) on this cover
gives the cocycle condition, so \(L\) descends to \(X\).
Linearizations of the trivial bundle are the characters of the
constant group of order two, namely \(\mu_2\).  These observations
give the asserted kernel and local surjectivity on invariant
relative Picard classes.

We must identify the part of the Picard sheaf in this argument.
Translations act trivially on \(A^\vee\), so the invariant
subsheaf there is \(\ker(1-\sigma^\vee)\).
On each geometric fiber the N\'eron--Severi group of an abelian
variety is torsion-free.  Pullback therefore takes
\(\Pic^\tau_X\) into \(A^\vee\).
Conversely, suppose that a descended line bundle \(N\) pulls
back to an algebraically trivial line bundle on \(A\).
For the finite locally free double cover \(p:A\to X\),
\[
 \operatorname{Nm}_p(p^*N)=N^{\otimes2}.
\]
The norm takes the identity component into the identity
component.  Thus twice the N\'eron--Severi class of \(N\)
vanishes on every geometric fiber.  It belongs to
\(\Pic^\tau_X\), as required.  This reasoning is compatible
with arbitrary base change.  The local surjectivity and the
character kernel identify the last map with a
\(\mu_2\)-torsor, not merely a map with two geometric points
in each fiber.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{igusa:flat-picard}]
Lemma~\ref{igusa:cover} and
Proposition~\ref{igusa:fixed-elliptic} provide the abelian
extension and its involution.  Lemmas~\ref{igusa:dual-fixed}
and \ref{igusa:picard-descent} give the two displayed exact
sequences.  Their right maps are finite locally free of ranks
four and two.  The composite to \(F^\vee\) is therefore finite
locally free of rank eight.

For completeness, the relative torsion Picard functor is
represented by an algebraic space of finite presentation in this
setting \cite[Theorem 2.1]{picard:LaurentSchroer}.
Its degree-zero cohomological flatness hypothesis follows
universally from descent of functions along \(A\to X\) and
the equality of the functions of \(A\) with those of the base.
A finite algebraic space over the scheme \(F^\vee\) is a scheme.
The finite locally free morphism to the smooth \(R\)-scheme
\(F^\vee\) proves the claimed flatness.
\end{proof}

\section{Graph quotients and complete deformation rings}
\label{igusa:hull-section}

\begin{proposition}[Classification of the linear data]
\label{igusa:graph}

Fix a compatible étale basis for \(F_0^\vee[2^\infty]\).
The marked data \((A,\sigma,F)\) of
Proposition~\ref{igusa:fixed-elliptic} are equivalent to
elliptic deformations \(E,F\) of \(E_0,F_0\), together with
\[
 Q\in E^\vee[2](R),\qquad Q_k=0.
\]
Under Cartier duality \(Q\) corresponds to a homomorphism
\[
 h_Q:E[2]\longrightarrow F[2]^0\simeq\mu_2.
\]
The corresponding abelian surface and involution are
\[
 A=(E\times F)/\operatorname{graph}(h_Q),
 \qquad \sigma\ \text{induced by }(-1,1).
\]
The special marking of the quotient is induced by
\((e,f)\mapsto(2e,f)\).  To obtain an affine involution lifting
\(\tau_0\), one must still choose \(c\) reducing to \((0,P)\)
and satisfying \((1+\sigma)c=0\).
\end{proposition}
\sourcecredit{The deformation input is Katz's \cite[Theorems~1.2.1 and~2.1, pp.~143 and~148--149]{picard:Katz}; finite duality and quotients are supplied by \cite[Exposé~VIII, Proposition~3.3.1, pp.~254--258]{picard:SGA7} and \cite[Tag~07S7]{picard:Stacks}. The graph description is proved here.}

\begin{proof}
Let \(\rho:A\to E=A/F\).  Since \(1-\sigma\) vanishes on
\(F\), it factors uniquely as \(a\rho\), with
\[
 a:E\longrightarrow A,\qquad \rho a=[2].
\]
Consider
\[
 \Phi:E\times F\longrightarrow A,\qquad
 (e,f)\longmapsto a(e)+f.
\]
It is fppf surjective: lift a point of \(E\) through \([2]\),
and then correct by a point of \(F\).  Its kernel is the graph
of \(h=-a|_{E[2]}\), viewed in \(F[2]\).
On the special fiber \(a(e)=(2e,0)\), so \(h_k=0\).
The composite from \(E[2]\) to the étale quotient of \(F[2]\)
vanishes, since a morphism to an étale group over a nilpotent
thickening is determined by its reduction.  Hence \(h\) lands
in \(F[2]^0\).

The chosen basis identifies \(F[2]^0\) with \(\mu_2\).
Cartier duality identifies
\(\Hom(E[2],\mu_2)\) with \(E^\vee[2](R)\); the vanishing of
the special homomorphism is precisely \(Q_k=0\).
This constructs the data in the statement.

Conversely, the graph is finite locally free, and its quotient
in the product of elliptic schemes is an abelian scheme.
The involution \((-1,1)\) preserves the graph, because
\(-e=e\) and \(2h_Q(e)=0\) on \(E[2]\).
It fixes the image of \(F\) and induces \(-1\) on the
quotient \(E\), where the quotient map is induced by
\((e,f)\mapsto2e\).  The graph has trivial intersection with
\(0\times F\), so \(F\) embeds.  The formula for the special
marking follows from \(h_{Q,k}=0\).  The two constructions are
inverse, including their markings.
\end{proof}

\begin{lemma}[Formal two-torsion]
\label{igusa:two-torsion}

The deformation of an elliptic curve \(E_0\), together with a
point of \(E^\vee[2]\) reducing to zero, has complete local
parameter ring
\[
 D_{\mathrm{ord}}=W[[t,s]]/(s^2+2s)
\]
in the ordinary case, and
\[
 D_{\mathrm{ss}}=W[[t,s]]/(s^4-ts^2-2s)
\]
in the supersingular case.
In the second case we may use
\[
 E_t:\ y^2+txy+y=x^3,\qquad s=X/Y
\]
in the chart of the origin of its projective Weierstrass model.
\end{lemma}
\sourcecredit{The ordinary deformation coordinate is Katz's \cite[Theorem~2.1, pp.~148--149]{picard:Katz}, and the Weierstrass framework is \cite[Tags~072S--072T]{picard:Stacks}. The inversion and exact quadratic and quartic equations are the calculations below.}

\begin{proof}
We identify an elliptic curve with its dual by its canonical
principal polarization.  Its marked deformation space is a
formal disc over \(W\).  In the ordinary case the connected
formal two-divisible group is identified with
\(\widehat{\mathbb G}_m\) after a Tate basis is fixed.
Writing its point as \(1+s\), the two-torsion equation is
\((1+s)^2=1\), which gives \(D_{\mathrm{ord}}\).

Over our algebraically closed field a supersingular elliptic
curve is isomorphic to \(y^2+y=x^3\).  The displayed family
has discriminant \(t^3-27\), a unit.  We recall why it is a
versal Weierstrass chart, rather than assume that a one-parameter
family is automatically versal.  Starting with a lifted
Weierstrass equation, use the usual changes
\[
 x=\lambda^2 x'+r,\qquad
 y=\lambda^3 y'+b x'+d .
\]
At the given special equation the Jacobian for eliminating
\((a_2,a_3-1,a_4,a_6)\), in the variables
\((r,\lambda-1,b,d)\), is
\[
 \begin{pmatrix}
 3&0&0&0\\
 0&-3&0&2\\
 0&0&-1&0\\
 0&0&0&-1
 \end{pmatrix}.
\]
Its determinant is \(-9\), a unit.  The formal implicit
function theorem therefore normalizes those four coefficients,
leaving \(a_1=t\).
The marked elliptic curve has no infinitesimal automorphism
fixing its origin.  This gives the asserted formal
one-parameter chart; the general Weierstrass presentation is
\cite[Tags 072S and 072T]{picard:Stacks}.

In the chart \(Y\ne0\) set \(w=Z/Y\).  The equation is
\[
 w(1+ts+w)=s^3.
\]
It determines a unique \(w=w(t,s)\in s^3W[[t,s]]\).
Inversion sends
\[
 (s,w)\longmapsto
 \left(-\frac{s}{1+ts+w},-\frac{w}{1+ts+w}\right).
\]
The fixed locus in the formal curve has equation
\(s(2+ts+w)=0\).  The second coordinate equation is redundant
because \(w\) is divisible by \(s\).  In its coordinate ring
we have the integral identity
\[
 (w-1)s(2+ts+w)=s^4-ts^2-2s.
\]
Since \(w-1\) is a unit, this is exactly the fixed ideal.
It proves the claimed two-torsion equation with its sign
over \(W\), before reduction modulo two.
\end{proof}

\begin{proposition}[The affine parameter and the unpointed hull]
\label{igusa:affine-hull}

The marked data \((A,0,\sigma,c)\), with
\(\tau=t_c\sigma\) lifting \(\tau_0\) and \(\tau^2=1\),
are represented by \(D[[u,v]]\), where \(D\) is the ring of
Lemma~\ref{igusa:two-torsion}.  Forgetting the origin gives a
formally smooth transformation to the marked unpointed
deformation functor of \(X_0\), and it induces an isomorphism
on tangent spaces.  Thus \(D[[u,v]]\) is a miniversal hull of
that unpointed functor.
\end{proposition}
\sourcecredit{Katz's deformation-coordinate framework \cite[Theorem~2.1, pp.~148--149]{picard:Katz} and Kummer theory \cite[Tag~03PK]{picard:Stacks} are used. The norm calculation and the distinction between pointed representation and the unpointed hull are proved here.}

The data \((E,Q,F)\) are parametrized by \(D[[q_F-1]]\), where
\(q_F\) is the Serre--Tate parameter of \(F\).  The point \(c\) has to
reduce to \((0,P)\) and to satisfy the norm relation, which confines it
to a \(\mu_2\)-torsor over \(E\).  We write that torsor by a Kummer
equation over the formal neighbourhood of the origin of \(E\).  Solving
the equation for \(q_F\) trades the parameter of \(F\) for the two free
parameters \(u\) and \(v\) of \(c\).  Forgetting the origin of \(A\) does
not change the tangent space, because in characteristic two the
translations by first-order points commute with \(\tau\).

\begin{proof}[Proof by a Kummer equation]
Proposition~\ref{igusa:graph} identifies the linear data with
\((E,Q,F)\).  Write \(q_F\) for the ordinary Serre--Tate
parameter of \(F\), normalized so that the component of \(F[2]\)
reducing to \(P\) is the \(\mu_2\)-torsor of square roots of
\(q_F\).  The parameter ring before choosing \(c\) is
\(D[[q_F-1]]\).

On the graph quotient the norm \(1+\sigma\) is induced by
\((e,f)\mapsto2f\).  Its part reducing to \((0,P)\) is
\[
 K_P=(E\times F[2]_P)/\operatorname{graph}(h_Q).
\]
The map \(K_P\to E\), induced by \([2]\) on the first factor,
is a \(\mu_2\)-torsor.  It is the contracted product of the
constant torsor \(F[2]_P\) and the torsor obtained by pushing
out \([2]:E\to E\) along \(h_Q\).  The latter depends only
on \((E,Q)\) and has a canonical trivialization over the
origin of \(E\).

Let \(v\) be a formal coordinate of \(E\) at the origin.
Over the local ring \(D[[v]]\), every line bundle is trivial;
the fppf Kummer description therefore writes this latter
torsor as
\[
 z^2=b(t,s,v),\qquad
 b\in D[[v]]^\times,\qquad b(t,s,0)=1 .
\]
The normalized value follows from its trivialization at the
origin.  Hence a point \(c\) is specified by \(v\) and a
square root reducing to one in
\[
 z^2=q_F b(t,s,v).
\]
Write \(z=1+u\).  We solve for the elliptic deformation
parameter, not for an unchosen square root:
\[
 q_F=\frac{(1+u)^2}{b(t,s,v)} .
\]
Thus the pointed affine data are represented by \(D[[u,v]]\).
Rigidity of homomorphisms reducing to the identity ensures
that this describes the marked isomorphism classes with an
origin, with no additional infinitesimal group automorphisms.

Forgetting the origin is formally smooth.  Indeed a lifting of
the surface lifts its étale cover, and a given origin on a
smaller Artinian quotient lifts by smoothness.  Over the dual
numbers, two origins differ by
\(d\in\epsilon\Lie(A_0)\).  The differential of
\(\sigma_0=(-1,1)\) is the identity in characteristic two,
so \(\sigma(d)=d\).  Translation by \(d\) commutes with the
affine involution and descends to a marked automorphism of the
surface.  The two origin choices therefore determine the
same tangent vector in the pointed description up to the
required isomorphism.  The forgetful map is bijective on
tangent spaces.  Formal smoothness and this tangent
isomorphism are exactly the hull assertion.
\end{proof}

\subsection{An equivalent calculation by the norm map}
\label{igusa:norm-hull-proof}

We can also obtain the two free parameters directly from the
formal norm equation.  This records the role of the affine
relation without choosing a Kummer presentation.
Over \(D[[q_F-1]]\), let \(c_0\in F\) be the canonical
division point reducing to \(P\).  In multiplicative formal
coordinates \(2c_0=q_F\).  Since the formal projection
\(\widehat A\to\widehat E\) is smooth, choose a formal
scheme section \(b(u)\) with \(b(0)=0\).
Every displacement of \(c_0\) has a unique expression
\[
 b(u)+(1+v)
\]
using the formal group of \(F\) for the second term.
The value \((1+\sigma)b(u)\) lies in \(F\); denote its
multiplicative coordinate by \(n(t,s,q_F,u)\).
It is one at \(u=0\).  The equation for \(c\) is then
\[
 q_F\,n(t,s,q_F,u)(1+v)^2=1.
\]
The derivative of its left side with respect to \(q_F-1\)
at the origin is one: \(n-1\) is divisible by \(u\).
The formal implicit function theorem eliminates \(q_F-1\),
again leaving \(D[[u,v]]\).  The tangent and origin argument
of Proposition~\ref{igusa:affine-hull} applies unchanged.

\begin{proposition}[Effectivity on the complete base]
\label{igusa:effectivity}

The formal families attached to the two rings in
Theorem~\ref{igusa:hulls} are induced by smooth projective
families over the entire spectra of those rings.
\end{proposition}
\sourcecredit{The finite-quotient and Weierstrass inputs are \cite[Tags~07S7 and~072S--072T]{picard:Stacks}, together with the duality framework \cite[Lemma~1.3, pp.~6--7]{picard:ACM}. The explicit construction gives effectivity; for the deformations with \(s=0\) Partsch obtains it from a relatively ample divisor and Grothendieck's existence theorem \cite[Proposition~6.8]{picard:Partsch}.}

\begin{proof}
Let \(C=D[[u,v]]\) be either complete ring.
We take the elliptic family \(E\) in a Weierstrass chart.
In the supersingular case it is the displayed \(E_t\).
In the ordinary case a chart \(y^2+xy=x^3+a\), with \(a\)
a unit, is versal: its \(j\)-invariant has nonzero derivative
at the ordinary special curve.  Reparametrizing it by the
Serre--Tate coordinate gives an elliptic scheme on the
complete ring, not merely on its successive quotients.
The same construction gives the ordinary family \(F\).
The formula for \(q_F\) in the previous proof is a genuine
map of complete local rings and hence a base change of that
family.

The formal two-torsion point \(Q\) is an actual point of
\(E^\vee[2](C)\).  Equivalently its compatible finite-level
coordinates give a map to the finite coordinate algebra.
In the supersingular chart it is visibly
\([s:1:w(t,s)]\).  Cartier duality therefore gives an actual
graph subgroup, and
\[
 A=(E\times F)/\operatorname{graph}(h_Q)
\]
is an abelian scheme over \(\Spec C\).
The finite Kummer torsor above the formal point \(v\)
has the effective section \(z=1+u\); it supplies an actual
point \(c\in A(C)\).  One can equally take compatible
coordinates of \(c\) in an affine neighborhood of its
special point and use completeness of \(C\).
Thus \(\tau=t_c\sigma\) is an actual involution.

We spell out the projectivity needed for the quotient.
The kernel of \(E\times F\to A\) is killed by two.
Consequently multiplication by two factors through an
isogeny \(g:A\to E\times F\).  Pullback by \(g\) of a
product polarization is ample on \(A\).
If \(L\) is this line bundle, then
\(L\otimes\tau^*L\) is ample and has its canonical
linearization under \(\tau\).

The fixed locus of \(\tau\) is closed in the proper
\(C\)-scheme \(A\), and its special fiber is empty.
A nonempty closed subset of the spectrum of a local ring
contains the closed point.  Properness therefore makes the
whole fixed locus empty.  Finite quotient descent now gives
a projective scheme \(X=A/\langle\tau\rangle\), with the
ample descended line bundle.  The cover \(A\to X\) is
étale, so \(X/C\) is smooth.  Its completion is the
formal family constructed above.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{igusa:hulls}]
Lemma~\ref{igusa:two-torsion} computes \(D\);
Proposition~\ref{igusa:affine-hull} supplies its two formal
variables and the unpointed miniversality statement;
Proposition~\ref{igusa:effectivity} supplies the projective
family on the complete spectrum.  No assertion of
prorepresentability of the unpointed functor is used.
\end{proof}

\section{The infinitesimal obstruction}
\label{igusa:infinitesimal-section}

\begin{proposition}[An off-diagonal ordinary deformation]
\label{igusa:off-diagonal}

For the curves and the dual-number ring of
Theorem~\ref{igusa:infinitesimal-obstruction}, choose étale
Tate bases and use the convention that the rows of a
Serre--Tate matrix index the abelian variety and the columns
index its dual.  There is an abelian surface \(A/R\) with
\[
 q_A=
 \begin{pmatrix}
 1&1+\epsilon\\
 1&1
 \end{pmatrix}.
\]
The endomorphism \((-1,1)\) lifts to an involution \(\sigma\).
There is a point \(c_0\) lifting \((0,P)\) with
\(2c_0=0\) and \(\sigma(c_0)=c_0\).
The affine involution \(t_{c_0}\sigma\) is free and its
quotient \(X/R\) is smooth and projective.
\end{proposition}
\sourcecredit{Katz gives the ordinary matrix deformation and homomorphism-lifting criterion \cite[Theorem~2.1, pp.~148--149]{picard:Katz}. The chosen matrix, affine norm solution and quotient calculation are supplied here.}

\begin{proof}
The curve \(y^2+xy=x^3+1\) has invertible discriminant in
characteristic two and nonzero Hasse invariant \(a_1=1\).
Its inverse map is \((x,y)\mapsto(x,y+x)\), so \(P=(0,1)\)
is the nonzero rational point of order two.

The ordinary Serre--Tate theorem constructs \(A\) from the
displayed matrix.  The homomorphism criterion for
\((-1,1)\) imposes the squares of the two off-diagonal
parameters to be one.  This is satisfied because
\((1+\epsilon)^2=1\).  Rigidity makes its lift an involution.
The second row is \((1,1)\), so the inclusion of \(F_0\)
lifts to its constant ordinary deformation, with parameter
\(q_F=1\).  The point \(P\) therefore lifts inside this
subgroup with order two and remains fixed by \(\sigma\).
Its image is \(c_0\).

The affine involution is free on the special fiber.  Its
fixed locus is proper and empty there, so it is empty.
The graph description of Proposition~\ref{igusa:graph}
gives a projective covering abelian scheme.  The quotient is
projective by finite quotient descent and smooth because its
cover is étale.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{igusa:infinitesimal-obstruction}]
Take the surface of Proposition~\ref{igusa:off-diagonal}.
Its torsion Picard scheme is flat by
Theorem~\ref{igusa:flat-picard}.
Write
\[
 \varphi:F_0\longrightarrow Y_0=F_0/\langle P\rangle .
\]
The projection to \(Y_0\) descends from \(A_0\) to \(X_0\);
it has geometrically connected elliptic fibers and a section
induced by \(\{0\}\times F_0\).  Pullback embeds
\(Y_0^\vee\) in \(\Pic^0_{X_0/k}\).  The two Picard
sequences above show that the latter has dimension one, so
\[
 Y_0^\vee=(\Pic^0_{X_0/k})_{\mathrm{red}} .
\]
Pullback to the covering abelian surface is the homomorphism
\[
 h_0:Y_0^\vee\xrightarrow{\varphi^\vee}F_0^\vee
 \longrightarrow E_0^\vee\times F_0^\vee .
\]
The isogeny \(\varphi\) is étale of degree two.  Its dual
has kernel \(\mu_2\), and it is an isomorphism on the
étale two-adic Tate modules.

Suppose an abelian scheme \(B/R\), with special fiber
identified with \(Y_0^\vee\), maps to \(\Pic^\tau_{X/R}\)
as in the theorem.  Its composite to \(A^\vee\) lifts
\(h_0\).  The scheme \(B\) is ordinary elliptic, but we
impose no condition on its deformation parameter.
Choose a generator \(b\) of its étale Tate module whose
image is the chosen generator of the \(F_0^\vee\) factor,
and let \(e\) be the generator in the \(E_0\) factor of
the Tate module of \(A_0^{\vee\vee}\).
Katz's homomorphism criterion would require
\[
 q_B(b,h_0^\vee e)=q_{A^\vee}(h_0b,e).
\]
The left side is one because \(h_0^\vee e=0\).
Duality of the Serre--Tate pairing identifies the right
side with
\[
 q_A(e,F_0^\vee)=1+\epsilon\ne1,
\]
a contradiction.  Changing the chosen generators by odd
two-adic units leaves this nontrivial value nontrivial.
The argument excludes all choices of the abelian source
\(B\), not only a fixed proposed deformation.

If the Albanese fibration lifted to a smooth proper curve
\(C/R\), smoothness would lift a point of \(Y_0\) to \(C\).
The pointed curve \(C\) would be elliptic, and pullback
would give
\[
 C^\vee\longrightarrow\Pic^\tau_{X/R}
\]
with special fiber the excluded inclusion.  Such a
fibration therefore does not lift.
\end{proof}

\section{A degree jump over a Witt trait}
\label{igusa:trait-section}

\begin{proof}[Proof of Theorem~\ref{igusa:trait-obstruction}]
We take \(\mathcal X=(E\times F)/\Gamma\), where
\(\Gamma\simeq(\ZZ/2)^2\) is generated by \(\tau\) and by the translation
\(h\) by a point of order two whose \(F\)-component \(Q_F\) is nonzero on
the generic fiber and zero on the special fiber.  The Albanese variety of
a fiber is then the quotient of \(F\) by the group generated by \(P_F\)
and \(Q_F\), which has order four on the generic fiber and two on the
special fiber.  An abelian subscheme with the required fibers would map
to \(F^\vee\) by an isogeny whose degree is four at one point of the base
and two at the other.

Put \(R=W(k)\), and take two labeled copies \(E,F\) of
the elliptic curve
\[
 Y^2Z+XYZ=X^3+XZ^2,\qquad O=[0:1:0],\quad P=[0:0:1].
\]
Its Weierstrass invariants are
\[
 b_2=1,\qquad b_4=2,\qquad b_6=0,\qquad b_8=-1,
 \qquad \Delta=-63.
\]
The discriminant is a unit, and its special fiber is
ordinary.  Inversion is
\([X:Y:Z]\mapsto[X:-Y-X:Z]\), which fixes \(P\).

Let \(w\in\mathbb Z_2\subset W(k)\) be the unique root
reducing to zero of
\[
 2w^2-w+8=0.
\]
Hensel's lemma applies because \(4w-1\) is odd.
The identity \(w=8+2w^2\) gives \(v_2(w)=3\).
The point
\[
 Q=[-2:1:w]
\]
is on the curve: substituting in its equation gives
\(-w=-8-2w^2\).  Inversion fixes \(Q\), so it is a
two-torsion point.  It reduces to \(O\) and is nonzero on
the generic fiber.

On \(E\times F\) define
\[
 h(x,y)=(x+P_E,y+Q_F),\qquad
 \tau(x,y)=(-x,y+P_F).
\]
They are commuting involutions.  The element \(h\) is
free because of \(P_E\); \(\tau\) is free because of
\(P_F\); and \(h\tau\) is free because of \(P_F+Q_F\).
The last point is nonzero on both geometric fibers, since
on the special fiber it is \(P_F\), and \(P_F,Q_F\) are
distinct on the generic fiber.  Thus the constant group
\(\Gamma=(\mathbb Z/2)^2\) acts freely.
The quotient
\[
 \mathcal X=(E\times F)/\Gamma
\]
is smooth and projective over \(R\).
After quotienting first by \(h\), its special cover is
\[
 A_k=(E_k/\langle P_E\rangle)\times F_k
\]
with remaining involution \((-1,t_{P_F})\).  This is the
required ordinary classical Igusa special fiber.

Let \(A=(E\times F)/\langle h\rangle\).
The map \(F\to A\), \(y\mapsto[(0,y)]\), is an elliptic
subgroup: the graph of \((P_E,Q_F)\) meets \(0\times F\)
trivially.  Its quotient is \(E/\langle P_E\rangle\).
The linear involution induced by \((-1,1)\) is \(1\)
on \(F\) and \(-1\) on this quotient.  The two descent
lemmas apply over \(R\) itself, rather than merely over
its Artinian quotients.  They make
\[
 \Pic^\tau_{\mathcal X/R}\longrightarrow F^\vee
\]
finite locally free of rank eight.  This proves the asserted
flatness.

We compute the reduced Picard varieties through the Albanese
universal property on each geometric fiber.  A pointed map
from \(E\times F\) to an abelian variety is a sum of
homomorphisms from \(E\) and \(F\).
Invariance under \(\tau\) forces the homomorphism from \(E\)
to be killed by two, and hence to be zero: an abelian
variety cannot have a nonzero homomorphic image contained
in a finite group scheme.  The homomorphism from \(F\)
must kill \(P_F\), and invariance under \(h\) further
requires it to kill \(Q_F\).
Conversely these conditions suffice for descent.  Therefore
the Albanese variety of the fiber is
\[
 F/\langle P_F,Q_F\rangle .
\]
For \(f:F\to\mathcal X\), \(y\mapsto[(0,y)]\), the
composite with the Albanese morphism is this quotient
isogeny.

On the geometric generic fiber the two distinct nonzero
two-torsion points generate \(F[2]\), of order four.
On the special fiber \(Q_F=0\) and \(P_F\) generates
an étale subgroup of order two.  Dualizing the quotient
isogenies gives the restriction degrees
\[
 \deg f_{\overline\eta}^{\,*}=4,\qquad
 \deg f_k^{\,*}=2
\]
on the reduced neutral Picard varieties.

If an abelian subscheme \(B\subset\Pic^\tau_{\mathcal X/R}\)
had these varieties as all of its geometric fibers, it
would be elliptic.  Its composite to \(F^\vee\) would be
an isogeny on every geometric fiber.  It is proper and
quasi-finite, hence finite, and is an isogeny of abelian
schemes, hence locally free.  Alternatively, its source
and target are regular schemes smooth over the regular
trait, and finite equidimensionality gives flatness.
The rank of a finite locally free morphism is constant
on the connected target.  The two different degrees
contradict this constancy.
\end{proof}

\section{Three examples over Artinian rings}
\label{igusa:boundary-examples}

The following examples show how finite flat group schemes and
their torsors over an Artinian ring can behave in ways that the
special fiber and the tangent spaces do not detect.  They are used
in Remark~\ref{igusa:partsch-count} and in
Section~\ref{igusa:chai}.

\begin{example}[Finite groups do not have two-divisible rigidity]
\label{igusa:finite-group-rigidity}
Over \(R=k[\epsilon]/(\epsilon^2)\), the map
\[
 (\mathbb Z/2)_R\longrightarrow\mu_{2,R},
 \qquad 1\longmapsto1+\epsilon
\]
is a nonzero homomorphism whose special fiber is zero.
\end{example}
\sourcecredit{Katz's rigidity statements concern the full two-divisible groups \cite[Lemmas~1.1.1--1.1.3, pp.~141--143]{picard:Katz}.  The example shows that they have no analogue at a finite level.}

\begin{proof}
The equality \((1+\epsilon)^2=1\) verifies the group law,
and \(1+\epsilon\ne1\) verifies nonvanishing.  Reduction
sets \(\epsilon\) to zero.  Thus the rigidity used for
two-divisible groups cannot be transferred to one finite
torsion level.
\end{proof}

\begin{example}[A flat Kummer torsor with a smaller tangent image]
\label{igusa:flat-torsor}
Let
\[
 R=k[e_1,e_2,e_3,e_4]/(e_i e_j:1\le i,j\le4),\qquad
 T=\Spec R[z]/(z^2-e_1).
\]
Then \(T\to\Spec R\) is a \(\mu_2\)-torsor, finite locally
free of rank two, with no section over \(R\).
Its absolute tangent space at the closed point has dimension
four, whereas that of the trivial torsor has dimension five.
Its tangent image in the tangent space of \(\Spec R\) is
the three-dimensional hyperplane on which the \(e_1\)
coordinate is zero.  Nevertheless \(T\to\Spec R\) does
not factor through that proper closed subscheme.
\end{example}
\sourcecredit{The torsor is a Kummer torsor \cite[Tag~03PK]{picard:Stacks}.}

\begin{proof}
The algebra is free on \(1,z\).  Put \(v=1+z\); then
\(v^2=1+e_1\) is a unit.  Thus we have a Kummer torsor
on the unit \(v\), with coaction
\[
 v\longmapsto v\otimes u,\qquad
 z\longmapsto (1+z)\otimes u-1
\]
for the coordinate \(u\) of \(\mu_2\).
The ratio of the two units \(v\) on the fiber product
constructs the inverse of its torsor isomorphism.
In the coordinate \(u=1+y\), the action is
\(z\mapsto z+y+zy\).

In the maximal ideal of \(R[z]/(z^2-e_1)\) the element
\(e_1=z^2\) vanishes modulo the square.  A basis of the
cotangent space is
\[
 \overline z,\ \overline e_2,\ \overline e_3,\ \overline e_4 .
\]
For the trivial torsor \(R[z]/(z^2)\), the additional
class \(\overline e_1\) survives.  The description of the
tangent image follows by dualizing the induced cotangent
map.  On the other hand \(R\to R[z]/(z^2-e_1)\) is
injective, since the target is free with basis \(1,z\).
It cannot factor through \(R/(e_1)\).
Finally an element of \(R\) reducing to zero has square
zero, so it cannot square to \(e_1\).  A section would
give precisely such an element.
\end{proof}

\begin{example}[An ordinary two-torsion component without a section]
\label{igusa:elliptic-tangent}
Over \(R=k[\epsilon]/(\epsilon^2)\), the smooth ordinary
elliptic curve
\[
 E_\epsilon:\ y^2+xy=x^3+1+\epsilon
\]
has a nonidentity component of its two-torsion given by
\[
 x=0,\qquad (y-1)^2=\epsilon .
\]
This component is finite locally free of rank two over
\(R\) and has no \(R\)-section.
\end{example}
\sourcecredit{The Weierstrass framework is \cite[Tags~072S--072T]{picard:Stacks}.}

\begin{proof}
The discriminant is a unit and \(a_1=1\), which prove
smoothness and ordinarity.  Inversion is
\((x,y)\mapsto(x,y+x)\).  On the affine chart its fixed
locus has \(x=0\), after which the equation is
\(y^2=1+\epsilon\).
Writing \(a=y-1\) gives \(a^2=\epsilon\), with basis
\(1,a\) for its coordinate algebra.
Every element \(b+c\epsilon\) of \(R\) has square \(b^2\),
so this equation has no solution in \(R\).
\end{proof}

\section{The canonical abelian subscheme and obstructed deformations}
\label{igusa:complements}

Recall from the introduction the canonical abelian subscheme
\(\Pic^{00}_{X/S}\) of Grothendieck, whose dual carries the relative
Albanese map
\cite[Th\'eor\`eme~3.3 and Remarques~3.4, pp.~237--239]{picard:FGA}.
Laurent and Schr\"oer prove that a relative Albanese map exists if
and only if \(\Pic^\tau_{X/S}\) contains a family of maximal abelian
subvarieties
\cite[Definition~10.1 and Theorem~10.2]{picard:LaurentSchroer}.
For the deformations of a classical Igusa surface we now say exactly when
this happens.  The answer gives examples over every complete discrete
valuation ring of residue characteristic two.  We then read off from the
hulls of Theorem~\ref{igusa:hulls} that these surfaces have obstructed
deformations.  The last subsection describes, for every proper flat
commutative group scheme over a complete discrete valuation ring with
\(e\le p-1\), the closure of the neutral component of the generic fiber.

\begin{theorem}[When the Albanese fibration lifts]
\label{igusa:criterion}

Let \(X/R\) be a marked smooth proper deformation of \(X_0\) over an
Artinian local \(W\)-algebra \(R\) with residue field \(k\), and let
\((E,F,Q)\) be the data attached to its double cover by
Proposition~\ref{igusa:graph}.  The following conditions are equivalent.
\begin{enumerate}
\item[(a)] There are an abelian \(R\)-scheme \(B\) and a homomorphism
      \(B\to\Pic^\tau_{X/R}\) whose special fiber is the inclusion of
      \((\Pic^0_{X_0/k})_{\mathrm{red}}\).
\item[(b)] The Albanese fibration \(X_0\to F_0/\langle P\rangle\) lifts
      to a morphism from \(X\) to a smooth proper curve over \(R\).
\item[(c)] \(Q=0\).  Equivalently, \(A=E\times F\) with
      \(\sigma=(-1,1)\).
\end{enumerate}
Condition (a) holds if and only if the canonical abelian subscheme
\(\Pic^{00}_{X/R}\) exists.  A local homomorphism from one of the hulls
of Theorem~\ref{igusa:hulls} to \(R\) induces a deformation with these
properties if and only if it sends \(s\) to zero.  These deformations
are thus parametrized by \(W[[t,u,v]]\).
\end{theorem}
\sourcecredit{The equivalence of (a) and (b) is a case of Grothendieck's correspondence between morphisms to torsors under abelian schemes and homomorphisms from the dual abelian scheme to the Picard scheme \cite[Th\'eor\`eme~3.3(iii) and its proof, pp.~237--238]{picard:FGA}, and of \cite[Theorem~10.2]{picard:LaurentSchroer}. That they hold exactly when \(Q=0\) is proved here. The deformations with (b) are the fibered deformations of Partsch \cite[\S6]{picard:Partsch}; see Remark~\ref{igusa:partsch-count}.}

The implications from (c) to (b) and from (b) to (a) are
constructions.  For the implication from (a) to (c) we dualize the
homomorphism of (a) to a homomorphism \(g:A\to C\) of abelian schemes and
show by rigidity that it kills the image of \(1-\sigma\).  The kernel of
\(g\) on \(F\) is then an \'etale group scheme which contains the image
of \(h_Q\), and a homomorphism to an \'etale group scheme that vanishes
on the special fiber vanishes.

\begin{proof}
Suppose (c).  Then the graph of \(h_Q\) is \(E[2]\times0\), and
\((e,f)\mapsto(2e,f)\) identifies \(A\) with \(E\times F\) and
\(\sigma\) with \((-1,1)\); conversely this form of \((A,\sigma)\) gives
\(h_Q=0\).  Write \(c=(c_E,c_F)\).  Then
\((1+\sigma)c=(0,2c_F)\), so \(2c_F=0\).  Since \(c_F\) reduces to
\(P\ne0\), the sections \(0\) and \(c_F\) are disjoint, and
\(\langle c_F\rangle\subset F\) is a finite étale subgroup of order two.
The morphism
\[
 E\times F\longrightarrow F/\langle c_F\rangle,\qquad (e,f)\longmapsto[f],
\]
is invariant under \(\tau(e,f)=(-e+c_E,f+c_F)\).  It descends to \(X\)
and lifts the Albanese fibration.  This is (b).

That (b) implies (a) was shown at the end of the proof of
Theorem~\ref{igusa:infinitesimal-obstruction}: a section makes the curve
\(C\) elliptic, and pullback of line bundles is a homomorphism
\(C^\vee\to\Pic^\tau_{X/R}\) with the required special fiber.

Suppose (a).  Compose \(B\to\Pic^\tau_{X/R}\) with pullback to the double
cover, \(\Pic^\tau_{X/R}\to A^\vee\), and dualize.  This gives a
homomorphism of abelian schemes
\[
 g:A\longrightarrow C=B^\vee,\qquad g_k(e,f)=\varphi(f),
\]
where \(\varphi:F_0\to F_0/\langle P\rangle\) is the quotient isogeny;
the special fiber is the dual of the map \(h_0\) in the proof of
Theorem~\ref{igusa:infinitesimal-obstruction}.  The homomorphisms
\(g\sigma\) and \(g\) have the same special fiber, so they are equal by
rigidity \cite[Lemma~1.1.3, part~2), pp.~141--142]{picard:Katz}.
Recall from the proof of Proposition~\ref{igusa:graph} that
\(1-\sigma=a\rho\), where \(\rho:A\to E\) is the quotient map and
\(a:E\to A\) satisfies \(\rho a=[2]\).  From \(g(1-\sigma)=0\), and
because \(\rho\) is an epimorphism of fppf sheaves, we get \(ga=0\).

The restriction \(g|_F:F\to C\) lifts \(\varphi\).  It is a homomorphism
of elliptic curves over \(R\) whose special fiber is finite and flat of
degree two.  By the fiberwise criterion of flatness it is flat, and
being proper and quasi-finite it is finite.  Its kernel \(N\) is a
finite locally free group scheme of rank two with special fiber
\(\langle P\rangle\), which is étale.  So \(N\) is étale over \(R\).

Let \(e\) be a point of \(E[2]\).  Then \(\rho a(e)=2e=0\), so \(a(e)\)
lies in \(F\), and \(g(a(e))=0\), so \(a(e)\) lies in \(N\).  Hence
\(h=-a|_{E[2]}\) is a homomorphism \(E[2]\to N\).  Its special fiber is
zero, because \(a_k(e)=(2e,0)\).  A morphism from an \(R\)-scheme to an
étale \(R\)-scheme is determined by its special fiber.  So \(h=0\), which
is (c).

A homomorphism as in (a) is proper, and its special fiber is a
closed immersion.  So it is finite, and the cokernel of the map it
induces on structure sheaves is a coherent sheaf which vanishes modulo
the maximal ideal of \(R\), hence vanishes.  Thus the homomorphism is a
closed immersion.  Its image is an abelian subscheme of \(\Pic_{X/R}\)
whose underlying space is the neutral component of the fiber, that is,
the canonical abelian subscheme.  Conversely the inclusion of
\(\Pic^{00}_{X/R}\) is a homomorphism as in (a).

In both rings of Lemma~\ref{igusa:two-torsion} the point \(Q\) is the
point of the formal group with coordinate \(s\): it is \(1+s\) in
\(\mu_2\) in the ordinary case, and \(s=X/Y\) in the supersingular case.
So \(Q=0\) means \(s=0\), and the quotient of either hull by \(s\) is
\(W[[t,u,v]]\).
\end{proof}

\begin{remark}[The count of tangent directions]
\label{igusa:partsch-count}
Theorem~\ref{igusa:criterion} identifies the deformations with \(Q=0\)
with the fibered deformations of \cite[\S6]{picard:Partsch}, and it
accounts for a count made there.  Partsch gives
\(W[[t_E]]\otimes W[[q-1]][\sqrt q\,]\) as the hull of the Jacobian
deformations for \(p=d=2\) \cite[Proposition~6.2]{picard:Partsch}.
With \(x=\sqrt q-1\) we have \(q-1=2x+x^2\), so
\(W[[q-1]][\sqrt q\,]=W[[x]]\): this hull is \(W[[t_E,x]]\), and its
tangent space has dimension two.  The fibered deformations have
\(h^1(C_0,\Lie(X_0/C_0))=1\) more tangent directions, where
\(C_0=F_0/\langle P\rangle\)
\cite[Theorem~4.3 and Proposition~6.1]{picard:Partsch}.
That makes three, in agreement with \(W[[t,u,v]]\), whereas
\(h^1(X_0,\Theta_{X_0})=4\).  So in the equality
\(h^1(\Theta)-\dim\mathrm{Jac}(k[\epsilon])=h^1(C_0,\Lie(X_0/C_0))\),
stated after \cite[Proposition~6.2]{picard:Partsch} for all cases and
used to compare fibered and arbitrary deformations, the left side is two
and the right side is one when \(p=d=2\): the fourth direction is \(s\).
Accordingly the statement that the
Albanese fibration extends to every deformation
\cite[Proposition~6.6]{picard:Partsch} holds for the deformations with
\(Q=0\).  Its proof reduces the extension to the vanishing of the trace
\(1+\sigma\) on \(A[2]\) and deduces that vanishing from the special
fiber.  On \(A[2]\) the trace is \(h_Q\rho\), a homomorphism to
\(\mu_2\) that vanishes on the special fiber.  Such a homomorphism need
not vanish, as in Example~\ref{igusa:finite-group-rigidity}, and this
one vanishes exactly when \(Q=0\).

The same count applies when \((p,d)\) is \((3,3)\) or \((2,4)\), the
other cases in which \(d\) is a power of \(p\).  There too
\(h^1(\Theta)=4\) and \(h^1(C_0,\Lie(X_0/C_0))=1\)
\cite[Proposition~6.1]{picard:Partsch}, and the hulls
\(W[\pi]\otimes W[[q-1]][\sqrt[3]{q}\,]\) with \(\pi^2=3\) and
\(W[i]\otimes W[[q-1]][\sqrt[4]{q}\,]\) of the Jacobian deformations
\cite[Proposition~6.2]{picard:Partsch} have tangent spaces of dimension
two, because \(W[[q-1]][\sqrt[d]{q}\,]\) is the ring of power series in
\(\sqrt[d]{q}-1\), and \(W[\pi]\) and \(W[i]\) are generated over \(W\) by
one element of their maximal ideal.  The text after
\cite[Proposition~6.2]{picard:Partsch} gives the dimension three for
\(p=d=3\); since \(q-1=(\sqrt[3]{q}\,)^3-1\), the second factor has one
tangent direction, and the first has one.  So in these two cases the
fibered deformations again span three of the four tangent directions.  We
have not determined the remaining deformations of these surfaces.
\end{remark}

\begin{corollary}[Every complete discrete valuation ring]
\label{igusa:every-trait}

Let \(R\) be a complete discrete valuation ring which is a
\(W\)-algebra with residue field \(k\); its characteristic may be zero
or two.  There is a smooth projective \(R\)-scheme \(\mathcal X\) whose
special fiber is a classical Igusa surface, such that
\(\Pic^\tau_{\mathcal X/R}\) is flat over \(R\), while
\(\Pic_{\mathcal X/R}\) has no abelian subscheme whose geometric fibers
are the reduced neutral components of the fibers of
\(\Pic_{\mathcal X/R}\).
\end{corollary}
\sourcecredit{Raynaud proved that such an abelian subscheme exists whenever the absolute ramification index satisfies \(e<p-1\) and the special fiber is normal, and gave for every \(p\) and every \(e\ge p-1\) a smooth proper scheme for which it does not exist; its relative dimension is \(p+1\) in the simplest case \cite[Th\'eor\`eme~4.1.3, Remarque~4.1.4 and \S4.3, pp.~133--135 and 139--142]{degree:Raynaud}. His rings have characteristic zero. The corollary gives surfaces for \(p=2\), where every \(e\) is at least \(p-1\), and includes the rings of characteristic two.}

\begin{proof}
Suppose first that \(R\) has characteristic zero.  Take the base change
to \(R\) of the family \(\mathcal X/W\) of
Theorem~\ref{igusa:trait-obstruction}.  Flatness of the torsion Picard
scheme is preserved.  The proof of that theorem uses only that the base
is connected and that the restriction degrees on the geometric generic
fiber and on the special fiber are four and two; both remain true
over \(R\).

Suppose now that \(R\) has characteristic two, and let \(\pi\) be a
uniformizer.  Let \(E/R\) be the curve \(E_t\) of
Lemma~\ref{igusa:two-torsion} at \(t=\pi^2\),
\[
 E:\ y^2+\pi^2xy+y=x^3,\qquad Q=[\pi:1:\pi^3].
\]
Its discriminant \(\pi^6-27\) is a unit, and its special fiber is the
supersingular curve \(y^2+y=x^3\).  The point \(Q\) is the point
\(s=\pi\) of the formal group: in characteristic two
\(w=\pi^3\) solves \(w(1+ts+w)=s^3\), and
\(s^4-ts^2-2s=\pi^4-\pi^4=0\).  So \(Q\) is a point of \(E[2](R)\), it
reduces to the origin, and it is not zero.  Let \(F=F_0\otimes_kR\) with
its point \(P\), for an ordinary elliptic curve \(F_0\) over \(k\).
Identify \(E\) with its dual, and let \((A,\sigma)\) be the abelian
scheme with involution attached to \((E,F,Q)\) in
Proposition~\ref{igusa:graph}; the construction of the graph quotient
there works over any base.  Let \(c\) be the image of \((0,P)\).  Then
\(2c=0\) and \(\sigma(c)=c\), so \(\tau=t_c\sigma\) is an involution.
Its fixed locus is closed in the proper \(R\)-scheme \(A\) and has
empty special fiber, so \(\tau\) is free.  As in the proof of
Proposition~\ref{igusa:effectivity}, the quotient
\(\mathcal X=A/\langle\tau\rangle\) is smooth and projective over \(R\).
Its special fiber is the classical Igusa surface of \(E_k\), \(F_0\) and
\(P\), since \(Q_k=0\).  Lemmas~\ref{igusa:dual-fixed} and
\ref{igusa:picard-descent} hold over \(R\) and show that
\(\Pic^\tau_{\mathcal X/R}\to F^\vee\) is finite locally free of rank
eight.

Let \(B\subset\Pic_{\mathcal X/R}\) be an abelian subscheme whose
geometric fibers are the reduced neutral components.  For every
\(n\ge1\) the reduction of \(\mathcal X\) modulo \(\pi^n\) is a marked
deformation of its special fiber with data \((E,F,Q)\) modulo \(\pi^n\),
and the reduction of \(B\) satisfies (a) of
Theorem~\ref{igusa:criterion}.  Hence \(Q\) vanishes modulo \(\pi^n\)
for every \(n\), and \(Q=0\).  This is a contradiction.
\end{proof}

In characteristic two the supersingular curve is needed.  Let \(R\) be a
complete discrete valuation ring of characteristic two and \(X/R\) a
smooth proper scheme whose special fiber is a classical Igusa surface
with \(E_0\) ordinary.  The points \(Q\) of its reductions modulo the
powers of \(\pi\) form a point of \(\mu_2\) with values in the reduced
ring \(R\), which is \(1\).  So the conditions of
Theorem~\ref{igusa:criterion} hold modulo every power of \(\pi\).
Hence the canonical abelian subscheme exists over \(R\).  Indeed, the
canonical abelian subschemes \(B_n\) of the reductions modulo \(\pi^n\)
are unique, hence compatible.  They are elliptic curves, and the origin
is an ample divisor, so they are the reductions of an elliptic curve
\(B\) over \(R\).  As \(k\) is algebraically closed, \(X\) has a section,
and the inclusions of the \(B_n\) are given by compatible rigidified line
bundles on the reductions of \(X\times_RB\).  By Grothendieck's existence
theorem these come from a line bundle on \(X\times_RB\), that is, from a
morphism \(B\to\Pic_{X/R}\).  It is a homomorphism and a closed immersion,
because it is so modulo every power of \(\pi\), \(B\) is proper over
\(R\) and \(\Pic_{X/R}\) is separated.  Its closed fiber is the reduced neutral component, and so is its
generic fiber, because the Picard variety of the generic fiber has
dimension one, half the first Betti number.

\begin{proposition}[Hodge numbers and de Rham cohomology]
\label{igusa:hodge-de-rham}

Let \(X_0\) be a classical Igusa surface, with \(E_0\) ordinary or
supersingular.  Then \(\Omega^1_{X_0/k}\) is free of rank two, and
\[
 h^{10}=h^{01}=2,\qquad h^{20}=h^{02}=1,\qquad h^{11}=4 .
\]
The other Hodge numbers follow by Serre duality.  The de Rham
cohomology has dimensions \(1,4,6,4,1\), and the Hodge to de Rham
spectral sequence of \(X_0\) degenerates at \(E_1\).
\end{proposition}
\sourcecredit{That the tangent bundle is trivial goes back to Igusa; see the introduction of \cite[p.~191]{picard:MS}. The numbers \(h^0(\Omega^1)=2\), \(h^1(\Omega^1)=4\) and \(h^1_{\mathrm{dR}}=4\) are in Lang's table for the hyperelliptic surfaces in characteristic two \cite[Theorem~4.11, p.~497]{picard:Lang79}. The proposition, with \(E_0\) arbitrary, is \cite[Propositions~1.2 and~1.5]{picard:Chai}, with the proof given below; for \(E_0=F_0\) ordinary it is also \cite[Propositions~2.1 and~2.2]{picard:Zock}. In Kroon's classification these are the bielliptic surfaces of type (a1) with smooth Albanese map \cite[Remark~7.2.4 and Corollary~7.2.7]{picard:Kroon}.}

\begin{proof}
The sheaf \(\Omega^1_{A_0/k}\) is free on the invariant forms
\(\omega_E,\omega_F\).  Translations fix them, and
\((-1)^*\omega_E=-\omega_E=\omega_E\) in characteristic two.  Both forms
are invariant under the free involution \(\tau_0\) and descend, so
\(\Omega^1_{X_0/k}\simeq\OO^2\) and \(\omega_{X_0}\simeq\OO\).  Thus
\(h^{10}=2\) and \(h^{20}=1\), Serre duality gives \(h^{02}=1\), the
equality \(\chi(\OO_{X_0})=\chi(\OO_{A_0})/2=0\) gives \(h^{01}=2\), and
\(h^{11}=2h^{01}=4\).

Let \(G=\langle\tau_0\rangle\).  The cover \(A_0\to X_0\) is an étale
\(G\)-torsor, which gives a spectral sequence
\[
 E_2^{ij}=H^i\bigl(G,H^j_{\mathrm{dR}}(A_0/k)\bigr)\Longrightarrow
 H^{i+j}_{\mathrm{dR}}(X_0/k).
\]
Translations act trivially on the de Rham cohomology of \(A_0\), since
a morphism from the proper connected variety \(A_0\) to a linear group
is constant, and \(-1\) acts on \(H^1_{\mathrm{dR}}(E_0/k)\) as
\(-1=1\).  So \(G\) acts trivially on \(H^1_{\mathrm{dR}}(A_0/k)\), of
dimension four, and
\[
 E_2^{01}=k^4,\qquad E_2^{10}=H^1(G,k)=k,\qquad E_2^{20}=H^2(G,k)=k .
\]
The term \(E_2^{10}\) survives, and the kernel of
\(E_2^{01}\to E_2^{20}\) has dimension at least three, hence
\(h^1_{\mathrm{dR}}(X_0)\ge4\).  The Hodge spectral sequence gives
\(h^1_{\mathrm{dR}}\le h^{10}+h^{01}=4\).  So \(h^1_{\mathrm{dR}}=4\),
and \(h^3_{\mathrm{dR}}=4\) by duality.  The alternating sum of the
\(h^n_{\mathrm{dR}}\) equals that of the Hodge numbers, which is zero,
so \(h^2_{\mathrm{dR}}=6=h^{20}+h^{11}+h^{02}\).  Equality in every
degree is degeneration at \(E_1\).
\end{proof}

\begin{theorem}[Obstructed deformations]
\label{igusa:obstructed}

Let \(X_0\) be a classical Igusa surface.
\begin{enumerate}
\item The functor of marked deformations of \(X_0\) over Artinian local
      \(W\)-algebras with residue field \(k\) is not formally smooth.
      Neither is its restriction to \(k\)-algebras.
\item If \(E_0\) is ordinary, a deformation of \(X_0\) over
      \(k[\epsilon]/(\epsilon^2)\) with \(Q\ne0\) does not extend over
      \(k[\epsilon]/(\epsilon^3)\).  The surface of
      Theorem~\ref{igusa:infinitesimal-obstruction} is one.
\item If \(E_0\) and \(F_0\) are ordinary, then Frobenius is bijective
      on \(H^2(X_0,\OO_{X_0})\), and \(H^j(X_0,B^i)=0\) for all \(i\) and
      \(j\), where \(B^i\subset\Omega^i_{X_0/k}\) is the sheaf of exact
      forms.
\end{enumerate}
\end{theorem}
\sourcecredit{Zock stated (1) for \(E_0=F_0\) ordinary \cite[Corollary~3.5]{picard:Zock}.  His argument identifies all deformations with the fibered ones through \cite[Proposition~6.6]{picard:Partsch} and uses the ring \(W[[q-1]][\sqrt q\,]\).  By Theorem~\ref{igusa:criterion} and Remark~\ref{igusa:partsch-count} the fibered deformations are unobstructed, with ring \(W[[t,u,v]]\), and the obstruction lies in the direction \(s\) transverse to them.  His conclusion holds, by Theorem~\ref{igusa:hulls}. Part (3) uses \cite[Lemma~1.1, pp.~193--194]{picard:MS}; the surface is the example of the introduction of that paper. For \(E_0\) ordinary, that Frobenius is bijective on \(H^i(X_0,\OO)\) for every \(i\) is \cite[Proposition~1.6(i)]{picard:Chai}.}

\begin{proof}
Let \(H\) be the hull of Theorem~\ref{igusa:hulls}, so that
\(\Hom_W(H,-)\) maps to the deformation functor by a formally smooth
transformation which is bijective on tangent spaces.  If the deformation
functor were formally smooth, \(\Hom_W(H,-)\) would be too, and \(H\)
would be a ring of power series over \(W\).  Then \(H/2H\) would be a
ring of power series over \(k\).  But \(H/2H\) is
\(k[[t,s,u,v]]/(s^2)\) or \(k[[t,s,u,v]]/(s^4-ts^2)\), and neither is
reduced.  The ring \(H/2H\) is a hull for the restriction to
\(k\)-algebras, which gives the second sentence of (1).

For (2), let \(\xi\) be the deformation, induced by
\(\phi:H\to k[\epsilon]/(\epsilon^2)\).  By
Theorem~\ref{igusa:criterion}, \(\phi(s)=b\epsilon\) with \(b\ne0\).
If \(\xi\) extended over \(k[\epsilon]/(\epsilon^3)\), formal smoothness
of the transformation would give a lift
\(\phi':H\to k[\epsilon]/(\epsilon^3)\) of \(\phi\).  But
\(\phi'(s)=b\epsilon+a\epsilon^2\) has
\(\phi'(s)^2+2\phi'(s)=b^2\epsilon^2\ne0\).  For the surface of
Theorem~\ref{igusa:infinitesimal-obstruction} condition (a) of
Theorem~\ref{igusa:criterion} fails, hence \(Q\ne0\).

For (3), the trace \(a\mapsto a+\tau_0^*a\) from the functions of
\(A_0\) to those of \(X_0\) commutes with squaring.  The map it induces
from \(H^2(A_0,\OO)\) to \(H^2(X_0,\OO)\) therefore commutes with
Frobenius, and it is dual to the pullback
\(H^0(X_0,\omega)\to H^0(A_0,\omega)\), an isomorphism of lines.
Frobenius is bijective on
\(H^2(A_0,\OO)=H^1(E_0,\OO)\otimes H^1(F_0,\OO)\) because both curves are
ordinary.  So it is bijective on \(H^2(X_0,\OO)\).  For a smooth
projective variety with trivial cotangent bundle this is equivalent to
the vanishing of all \(H^j(X_0,B^i)\)
\cite[Lemma~1.1, pp.~193--194]{picard:MS}.
\end{proof}

\subsection{Two questions on varieties with trivial canonical bundle}
\label{igusa:two-questions}

We return to the conjecture of Achinger and Zdanowicz and to the
question of Brantner and Taelman recalled in the introduction.  Ward's
counterexample is the Calabi--Yau threefold of Addington and Bragg in
characteristic three \cite{picard:AB}: some of its lifts over \(W_2(k)\)
do not extend over \(W_3(k)\)
\cite[Theorem~B and Appendix~A]{picard:Ward}.

By Proposition~\ref{igusa:hodge-de-rham} and
Theorem~\ref{igusa:obstructed}, the classical Igusa surface of two
ordinary curves is a counterexample to the conjecture in dimension two,
with residue characteristic two, and it is a variety of the kind
Brantner and Taelman asked for.  It is even ordinary in the sense of
Bloch and Kato \cite{picard:BK}, its deformations over \(k\) alone are obstructed, and by
Theorem~\ref{igusa:obstructed}(2) the obstruction is met at the first
step.  A counterexample cannot have smaller dimension, since curves have
unobstructed deformations.

In the ordinary case the hull \(W[[t,s,u,v]]/(s^2+2s)\) is the ring of
the formal group \(\widehat{\mathbf G}_m^{\,3}\times\mu_2\), with
\(1+s\) the coordinate of \(\mu_2\).  This is the shape of the
deformation space in the theorem of Brantner and Taelman on
Serre--Tate coordinates \cite[Theorem~B]{picard:BT}, whose hypothesis
that \(H^d(X_{\bar k},\ZZ_p)\) be torsion-free does not hold here.
Indeed \(H^1(X_0,\ZZ/2)\) has order four, because it is the part of the
two-dimensional space \(H^1(X_0,\OO)\) fixed by Frobenius, which is
bijective there \cite[proof of Lemma~1.5, p.~196]{picard:MS}.  But
\(H^1(X_0,\ZZ_2)\) has rank one: a homomorphism from the fundamental
group of \(X_0\) to \(\ZZ_2\) is determined by its restriction to that
of \(A_0\), which must be invariant under \(\tau_0\), hence zero on the
Tate module of \(E_0\).  So \(H^2(X_0,\ZZ_2)\) has torsion.  Nori and Srinivas showed that an
ordinary variety with trivial tangent bundle has a canonical lifting to
\(W(k)\) \cite[Appendix, Theorem~1, p.~206]{picard:MS}.  The Igusa
surface shows that its deformation space need not be a formal torus,
as it is for an ordinary abelian variety; compare the summary of the
theory of Serre and Tate in \cite[\S1.2]{picard:AZ}, which includes
the ordinary varieties with trivial tangent bundle.

\subsection{Related work}
\label{igusa:related}

For the classical Igusa surface the scheme \(\Pic^\tau_{X_0/k}\) was
determined by Jensen: it is the product of
\((F_0/\langle P\rangle)^\vee\) and \(E_0^\vee[2]\)
\cite[Example~2.2, p.~205]{picard:Jensen}; see also
\cite[Proposition~4.1, p.~496]{picard:Lang79},
\cite[Propositions~1.3 and~1.4]{picard:Chai} and
\cite[\S3.9(i)--(iii), p.~35]{picard:ChaiOort}.  Fong, Maccan and Modin
determine the infinitesimal part of \(\Pic^0\) for all bielliptic and
quasi-bielliptic surfaces over an algebraically closed field
\cite[Theorem~F and \S5.3]{picard:FMM}; compare
\cite[Table~7.1]{picard:Kroon}.  The special fiber of the two exact
sequences of Theorem~\ref{igusa:flat-picard} agrees with these
descriptions.
R\"ossler and Schr\"oer study varieties with free tangent sheaf and note
that for them the existence of a relative Albanese map is unclear in
positive characteristic; they extend the Albanese map of the generic
fiber over the complement of a closed set of codimension two
\cite[Introduction and \S4]{picard:RS}.  For the family of
Theorem~\ref{igusa:trait-obstruction} that extension is defined over all
of \(\Spec W\): it is the morphism \(\mathcal X\to F/F[2]\) induced by
the second projection.  On the special fiber it is the Albanese map
followed by the quotient by \(\mu_2\), an inseparable isogeny of degree
two, so it is not an Albanese map there.

For Picard schemes, R\"ossler and Schr\"oer prove that the reduced closed
fiber of the closure \(\mathfrak A\) of Section~\ref{igusa:closures} is the
maximal abelian subvariety of the closed fiber, and that a relative
Albanese map exists when the fibers of the closure are reduced; they
write that it is unclear whether the closure is a family of subgroup
schemes, let alone of abelian varieties
\cite[Lemma~4.1(iii), Theorem~4.2 and the text before them]{picard:RS}.
For the family of Theorem~\ref{igusa:trait-obstruction} the closure is a
flat subgroup scheme, and it is not a family of abelian varieties.

By a theorem of Schr\"oer the quasi-bielliptic surfaces
\((E\times C)/\alpha_2\) in characteristic two, where \(C\) is the
cuspidal rational curve, do not lift to \(W(k)\)
\cite[Theorem~8.4]{picard:Schroeer}.  This is an application of a
criterion: a smooth proper \(Y\) over a perfect field \(k\) with
\(h^0(\OO_Y)=1\) and \(b_1=2(h^1(\OO_Y)-h^2(\OO_Y))\) does not lift to
\(W(k)\) when the group scheme
\(\Pic^0_{Y/k}/(\Pic^0_{Y/k})_{\mathrm{red}}\) has a direct summand
\(\alpha_{p^n}\) \cite[Theorem~4.3]{picard:Schroeer}.  Classical Igusa
surfaces are of a different kind.  Each of them lifts to \(W(k)\), by
Theorem~\ref{igusa:hulls} with \(s=0\), and that group scheme is
\(\mu_2\) when \(E_0\) is ordinary and \(E_0[2]\) when \(E_0\) is
supersingular.  The proof of the criterion uses a statement on closures
in proper flat group schemes
\cite[Proposition~4.1]{picard:Schroeer}, to which
Theorem~\ref{igusa:trait-obstruction} is an exception with \(e=p-1\).
Section~\ref{igusa:closures} gives the form in which the statement holds
for \(e\le p-1\), and that form suffices for the criterion.

\subsection{The closure of an abelian variety in a proper flat group scheme}
\label{igusa:closures}

Let \(R\) be a complete discrete valuation ring whose fraction field
\(K\) has characteristic zero and whose residue field \(k\) is
algebraically closed of characteristic \(p\), and let \(e\) be its
absolute ramification index.  Let \(\mathfrak G\) be a commutative group
scheme, proper and flat over \(R\), with connected closed fiber.  The
neutral component of \(\mathfrak G_K\) is an abelian variety.  Let
\(\mathfrak A\subset\mathfrak G\) be its closure, a closed subgroup
scheme which is proper and flat over \(R\).  The reduced closed fiber
\(\mathfrak G_{k,\mathrm{red}}\) is an abelian variety, and
\(L=\mathfrak G_k/\mathfrak G_{k,\mathrm{red}}\) is an infinitesimal
group scheme.  The case in view is a smooth proper \(R\)-scheme \(X\)
whose torsion Picard scheme is flat over \(R\), with \(\mathfrak G\) the
open and closed subgroup scheme of \(\Pic^\tau_{X/R}\) whose closed fiber
is the neutral component.  Then the canonical abelian subscheme of
\(\Pic_{X/R}\) exists if and only if \(\mathfrak A\) is an abelian
scheme, and it is then \(\mathfrak A\): an abelian subscheme with the
required fibers is flat and closed in \(\mathfrak G\) with generic fiber
\(\mathfrak A_K\), and an abelian scheme \(\mathfrak A\) has closed fiber
\(\mathfrak G_{k,\mathrm{red}}\) by dimension.

Raynaud proved that in this case \(\Pic^\tau_{X/R}\) is flat and
\(\mathfrak A\) is an abelian scheme with closed fiber
\(\mathfrak G_{k,\mathrm{red}}\) when \(e<p-1\)
\cite[Th\'eor\`eme~1, p.~88, and Th\'eor\`eme~4.1.3, p.~134]{degree:Raynaud}.
Schr\"oer states this for every \(\mathfrak G\) as above, over an
arbitrary discrete valuation ring for which the reduced parts of the
fibers are geometrically reduced, and adds that \(L\) is the closed
fiber of the finite flat group scheme
\(\Spec\Gamma(\mathfrak G,\OO_{\mathfrak G})\)
\cite[Proposition~4.1]{picard:Schroeer}.  For \(e\ge p-1\) this needs a
further hypothesis.  In Theorem~\ref{igusa:trait-obstruction}, where
\(e=1=p-1\), let \(\mathfrak G\) be the open and closed subgroup scheme
of \(\Pic^\tau_{\mathcal X/W}\) whose closed fiber is
\(\Pic^0_{X_0/k}\).  It is proper and flat over \(W\) with connected
closed fiber, and if \(\mathfrak A\) were an abelian scheme, it would be
the abelian subscheme that the theorem excludes.  Raynaud's examples
\cite[\S4.3]{degree:Raynaud} show the same.  The simplest example is the
following.  Let \(B/W\) be the canonical lift of an ordinary elliptic
curve in characteristic two, so that \(B[2]=\mu_2\times\ZZ/2\), and let
\(T=(1,1)\) and \(S=(-1,1)\), two points of order two with the same
nonzero reduction.  Then
\[
 \mathfrak G=(B/\langle T\rangle)\times_{B/B[2]}(B/\langle S\rangle)
\]
is the kernel of the surjective homomorphism \((a,b)\mapsto a-b\) from
\((B/\langle T\rangle)\times(B/\langle S\rangle)\) to \(B/B[2]\), so it
is a commutative group scheme, proper and flat over \(W\).  On the
generic fiber \(x\mapsto(x,x)\) is an isomorphism from \(B\) to
\(\mathfrak G\): it is injective because
\(\langle T\rangle\cap\langle S\rangle=0\) there, and both sides have
degree two over \(B/\langle T\rangle\).  On the closed fiber the two
factors and the two maps to \(B_0/B_0[2]\) coincide, and
\(\mathfrak G_k=\{(a,b):a-b\in\mu_2\}\) is isomorphic to
\((B_0/\langle T\rangle)\times\mu_2\), which is connected and not
reduced.  As \(\mathfrak G\) is flat, it is the closure of its generic
fiber.  So \(\mathfrak A=\mathfrak G\) is not an abelian scheme, and
\(\Gamma(\mathfrak G,\OO_{\mathfrak G})=W\) while \(L=\mu_2\).

The proof of \cite[Proposition~4.1]{picard:Schroeer} first shows that
\(\mathfrak A_K\) has good reduction; this part is used below.  It then
compares \(\mathfrak A\) with the abelian scheme \(\mathfrak A'\) that
has the same generic fiber, and concludes that \(\mathfrak A_k\) is
generically reduced because the two closed fibers have the same strict
transform in a common modification.  In the example \(\mathfrak A'=B\),
and the closed fiber of \(B\) maps onto the reduced closed fiber of
\(\mathfrak A\) with degree two, its kernel being \(\langle T\rangle\).
The strict transforms agree, and \(\mathfrak A_k\) is not reduced.  The
next proposition says what holds for \(e\le p-1\), hence over \(W(k)\)
for every \(p\).

\begin{proposition}[The closure for \(e\le p-1\)]
\label{igusa:closure}

Let \(R\), \(\mathfrak G\), \(\mathfrak A\) and \(L\) be as above, and
suppose that \(e\le p-1\).
\begin{enumerate}
\item The abelian variety \(\mathfrak A_K\) has good reduction.  If
\(\mathfrak A'\) is the abelian scheme over \(R\) with generic fiber
\(\mathfrak A_K\), the identity of \(\mathfrak A_K\) extends to a finite
surjective homomorphism \(h:\mathfrak A'\to\mathfrak A\), and
\(h_k\) maps \(\mathfrak A'_k\) onto \(\mathfrak G_{k,\mathrm{red}}\).

\item The kernel \(N\) of \(h_k\) is \'etale and killed by \(p\).  It is
zero when \(e<p-1\).

\item The quotient \(\mathfrak A_k/\mathfrak G_{k,\mathrm{red}}\) is a
group scheme of multiplicative type, killed by \(p\), of the same order
as \(N\).  Thus \(\mathfrak A\) is an abelian scheme if and only if
\(N=0\), and then \(h\) is an isomorphism.

\item The quotient \(\mathfrak G/\mathfrak A\) is a finite flat group
scheme over \(R\).  Its closed fiber is the quotient of \(L\) by the
subgroup scheme \(\mathfrak A_k/\mathfrak G_{k,\mathrm{red}}\) of
multiplicative type, and so it has the same unipotent part as \(L\).
\end{enumerate}
\end{proposition}
\sourcecredit{For the Picard scheme of a smooth proper scheme over a discrete valuation ring, Grothendieck states, without proof, that the identity of the generic fiber extends to a homomorphism from the abelian scheme \(\mathfrak A'\), that its closed fiber is surjective onto the reduced neutral component with kernel a finite \(p\)-group, and that the canonical abelian subscheme exists if and only if this closed fiber is an isomorphism \cite[Remarques~3.4, pp.~238--239]{picard:FGA}. For the Picard scheme of a proper flat scheme with normal special fiber, the homomorphism \(h\) and statement (2) are in Raynaud's theorem and its proof \cite[Th\'eor\`eme~4.1.3, 2) and 3), pp.~133--134]{degree:Raynaud}, where the kernel is treated by a lemma on finite flat group schemes \cite[Lemme~3.3.6, p.~130]{degree:Raynaud}; part 2) of that lemma is the nearest statement in print to the multiplicative type in (3). The proof of (2) below uses his criterion \cite[Proposition~3.3.5, pp.~128--129]{degree:Raynaud}. For smooth proper formal schemes with a section, (2) is also \cite[Corollary~4.6 and Remark~4.8]{picard:LiLiu}, stated for the dual isogeny of Albanese varieties, whose kernel is the Cartier dual of \(N\). Good reduction is proved as in \cite[Proposition~4.1]{picard:Schroeer}. For \(e<p-1\) the proposition gives the first assertion of that statement. We know no reference for the description of \(\mathfrak A_k/\mathfrak G_{k,\mathrm{red}}\) in (3), or for (4), when \(e=p-1\).}

We compare \(\mathfrak A\) with the abelian scheme \(\mathfrak A'\)
through the homomorphism \(h\) of (1), which Grothendieck and Raynaud use
for Picard schemes.  Raynaud's criterion for homomorphisms of finite flat
group schemes that are isomorphisms on the generic fiber, applied to the
torsion subgroups, gives (2).  For (3) we show that \(\mathfrak A\) is the
quotient of \(\mathfrak A'\times C\) by \(\mathfrak A'[p]\), where \(C\) is
the closure of the \(p\)-torsion of the generic fiber.  The non-reduced
part of \(\mathfrak A_k\) is then the cokernel of
\(\mathfrak A'_k[p]\to C_k\), and Cartier duality turns the statement on
the kernel into a statement on this cokernel.  Part (4) is formal.

\begin{proof}
Write \(g=\dim\mathfrak A_K\).  As \(\mathfrak G\) and \(\mathfrak A\)
are flat over \(R\), their closed fibers have pure dimension \(g\).  So
\(\mathfrak G_{k,\mathrm{red}}\) is an abelian variety of dimension
\(g\).  The reduced closed fiber of \(\mathfrak A\) is a closed subset of
it of the same dimension, so the two are equal.

(1) Choose a prime \(\ell\ne p\) that does not divide the order of
\(\mathfrak G_K/\mathfrak A_K\).  The kernel \(\mathfrak G[\ell^n]\) of
multiplication by \(\ell^n\) is proper over \(R\) with finite fibers,
hence finite.  Both fibers have order \(\ell^{2ng}\): the generic one is
\(\mathfrak A_K[\ell^n]\), and the closed one is
\(\mathfrak G_{k,\mathrm{red}}[\ell^n]\), because \(L\) is killed by a
power of \(p\).  So \(\mathfrak G[\ell^n]\) is flat over \(R\), hence
\'etale, and constant because \(R\) is strictly henselian.  Thus all
points of \(\mathfrak A_K\) of order a power of \(\ell\) are rational
over \(K\), and \(\mathfrak A_K\) has good reduction by the criterion of
N\'eron, Ogg and Shafarevich.  This is the argument of
\cite[Proposition~4.1]{picard:Schroeer}, where the criterion is quoted
from the book of Bosch, L\"utkebohmert and Raynaud on N\'eron models
\cite[Section~7.4, Theorem~5]{picard:BLR}.

Let \(\Gamma\subset\mathfrak A'\times_R\mathfrak G\) be the closure of
the graph of the inclusion of \(\mathfrak A'_K=\mathfrak A_K\) in
\(\mathfrak G_K\).  It is an integral closed subgroup scheme, flat over
\(R\), and its closed fiber has pure dimension \(g\).  The projection
\(\Gamma\to\mathfrak A'\) is proper and an isomorphism on generic
fibers, hence surjective.  On closed fibers it is a surjective
homomorphism of group schemes of dimension \(g\), so its kernel is
finite.  Thus \(\Gamma\to\mathfrak A'\) is finite and birational, and it
is an isomorphism because \(\mathfrak A'\) is normal.  The second
projection now gives a homomorphism \(h:\mathfrak A'\to\mathfrak G\).
It factors through \(\mathfrak A\), because \(\mathfrak A'\) is flat
over \(R\) and \(h_K\) does.  Its image is closed and contains
\(\mathfrak A_K\), so it is \(\mathfrak A\).  Hence \(h_k\) maps
\(\mathfrak A'_k\) onto the reduced closed fiber
\(\mathfrak G_{k,\mathrm{red}}\) of \(\mathfrak A\).  Both have
dimension \(g\), so \(N\) is finite, and \(h\), being proper with finite
fibers, is finite.

(2) Let \(\ell\ne p\) be any prime.  The closure of
\(\mathfrak A_K[\ell^n]\) in \(\mathfrak G\) is a finite flat group
scheme of order prime to \(p\), hence \'etale and constant, and \(h\)
maps the constant group scheme \(\mathfrak A'[\ell^n]\) to it by an
isomorphism on generic fibers, hence by an isomorphism.  So \(N\) has no
points of order prime to \(p\), and \(N\subset\mathfrak A'_k[p^n]\) for
some \(n\).  Let \(C_n\subset\mathfrak A\) be the closure of
\(\mathfrak A_K[p^n]\), a finite flat group scheme, and let
\(u_n:\mathfrak A'[p^n]\to C_n\) be the homomorphism induced by \(h\).
It is an isomorphism on generic fibers, and \(N\) is the kernel of its
closed fiber.  A finite flat commutative group scheme is a closed
subgroup scheme of a smooth affine group scheme, namely of the Weil
restriction of the multiplicative group from its Cartier dual.  So
Raynaud's criterion \cite[Proposition~3.3.5]{degree:Raynaud} applies to
\(u_n\), whose kernel has fibers of dimension zero.  If \(e<p-1\) the
kernel of \(u_n\) is flat over \(R\), hence zero.  If \(e=p-1\) its
closed fiber is an \'etale group scheme killed by \(p\).

(3) By (2) we have \(N\subset\mathfrak A'_k[p]\).  Put \(C=C_1\) and
\(u=u_1:\mathfrak A'[p]\to C\).  We first show that
\begin{equation}\label{igusa:closure:intersection}
 C_k\cap\mathfrak G_{k,\mathrm{red}}=u(\mathfrak A'_k[p]).
\end{equation}
The right side is contained in the left.  Since \(C\) is flat over
\(R\), every \(k\)-point of \(C_k\) is the specialization of a point of
\(C\) with values in the ring of integers \(R'\) of a finite extension
of \(K\).  The generic fiber of that point lies in \(\mathfrak A_K[p]\),
and it extends to an \(R'\)-point of the finite group scheme
\(\mathfrak A'[p]\).  So every \(k\)-point of \(C_k\) lies in
\(u(\mathfrak A'_k[p])\), and the reduced subgroup scheme of \(C_k\) is
contained in it.  Now \(C_k\) is the product of its neutral component
\(C_k^0\) and its reduced subgroup scheme, so it remains to treat
\(C_k^0\cap\mathfrak G_{k,\mathrm{red}}\).  This is an infinitesimal
subgroup scheme of \(\mathfrak G_{k,\mathrm{red}}\) killed by \(p\).
The isogeny \(h_k:\mathfrak A'_k\to\mathfrak G_{k,\mathrm{red}}\) has
\'etale kernel, so it is \'etale and identifies the infinitesimal
neighborhoods of the two origins.  A point \(x\) of such a neighborhood
with \(p\,h_k(x)=0\) has \(px\in N\), and \(px\) is infinitesimally near
the origin, so \(px=0\).  Hence \(h_k\) maps the neutral component of
\(\mathfrak A'_k[p]\) onto the largest infinitesimal subgroup scheme of
\(\mathfrak G_{k,\mathrm{red}}\) killed by \(p\), which proves
\eqref{igusa:closure:intersection}.

Consider the homomorphism
\[
 \psi:\mathfrak A'\times_R C\longrightarrow\mathfrak A,\qquad
 (x,c)\longmapsto h(x)+c .
\]
Its kernel contains the finite flat subgroup scheme
\(P=\{(x,-u(x)):x\in\mathfrak A'[p]\}\), and the two have the same
generic fiber.  Let \((x,c)\) be a point of the kernel of \(\psi_k\)
with values in a \(k\)-scheme.  Then \(h(x)=-c\) lies in
\(C_k\cap\mathfrak G_{k,\mathrm{red}}\), so by
\eqref{igusa:closure:intersection} there is, locally for the flat
topology, a point \(y\) of \(\mathfrak A'_k[p]\) with \(h(y)=h(x)\).
Then \(x-y\) lies in \(N\subset\mathfrak A'_k[p]\), so \(px=0\) and
\(c=-u(x)\).  Hence the kernel of \(\psi_k\) is \(P_k\).  The kernel of
\(\psi\) is finite over \(R\), and \(P\) is a closed subscheme of it
which is flat over \(R\) and has the same closed fiber, so the two are
equal by Nakayama's lemma.  Therefore the quotient
\((\mathfrak A'\times_R C)/P\), which is proper over \(R\), maps to
\(\mathfrak A\) by a proper monomorphism, that is, by a closed
immersion.  It is an isomorphism on generic fibers, and \(\mathfrak A\)
is the closure of its generic fiber, so
\[
 \mathfrak A=(\mathfrak A'\times_R C)/P .
\]
On closed fibers the image of \(\mathfrak A'_k\) is
\(\mathfrak G_{k,\mathrm{red}}\), and therefore
\[
 \mathfrak A_k/\mathfrak G_{k,\mathrm{red}}=C_k/u(\mathfrak A'_k[p])
 =\coker(u_k).
\]
The Cartier dual of \(u\) is again a homomorphism of finite flat group
schemes which is an isomorphism on generic fibers.  By the criterion
used in (2), the kernel of its closed fiber is \'etale and killed by
\(p\).  That kernel is the Cartier dual of \(\coker(u_k)\), which is
therefore of multiplicative type and killed by \(p\).  Its order is that
of \(\ker(u_k)=N\), because \(\mathfrak A'_k[p]\) and \(C_k\) have the
same order.  If \(N=0\), then \(\mathfrak A_k=\mathfrak G_{k,\mathrm{red}}\)
is smooth, so \(\mathfrak A\) is an abelian scheme, and the finite
birational morphism \(h\) is an isomorphism.  If \(\mathfrak A\) is an
abelian scheme, its closed fiber is reduced, so the quotient above is
trivial and \(N=0\).

(4) The quotient of \(\mathfrak G\) by the closed subgroup scheme
\(\mathfrak A\), which is proper and flat over \(R\), is an algebraic
space, proper and flat over \(R\), and its formation commutes with base
change.  Its fibers are finite, so it is a finite flat group scheme.
Its closed fiber is \(\mathfrak G_k/\mathfrak A_k\), the quotient of
\(L\) by \(\mathfrak A_k/\mathfrak G_{k,\mathrm{red}}\).  Since \(k\) is
perfect, \(L\) is the product of its part of multiplicative type and its
unipotent part, and a subgroup scheme of multiplicative type lies in the
first factor.
\end{proof}

In Theorem~\ref{igusa:trait-obstruction} the group \(N\) has order two
and \(\mathfrak A=\mathfrak G\): the degree four on the generic fiber is
the product of the order of \(N\) and the degree two on the special
fiber.  In the example above \(N=\langle T\rangle\), the group scheme
\(C\) is the closure of \(B_K[2]\), with closed fiber
\(\mu_2\times\mu_2\), and \(\mathfrak G=(B\times C)/B[2]\).

With (4) the criterion \cite[Theorem~4.3]{picard:Schroeer} follows as in
its proof.  Let \(Y\) be as there, and suppose that it lifts to a proper
flat \(\mathfrak Y\) over \(W(k)\); we may extend scalars to an
algebraic closure of \(k\).  As in that proof, the part \(\mathfrak G\)
of \(\Pic^\tau_{\mathfrak Y/W}\) over \(\Pic^0_{Y/k}\) is a commutative
group scheme, proper and flat over \(W\).  By (4) the group scheme
\((\mathfrak G/\mathfrak A)\otimes W_2\) lifts an infinitesimal group
scheme whose unipotent part is that of
\(\Pic^0_{Y/k}/(\Pic^0_{Y/k})_{\mathrm{red}}\), and so has
\(\alpha_{p^n}\) as a direct summand.  This is excluded by the first
assertion of \cite[Proposition~4.2]{picard:Schroeer}, whose proof does
not use the statement on closures.  So the criterion holds as stated,
and with it its application \cite[Theorem~8.4]{picard:Schroeer}.

\section{Comparison with earlier statements on these deformations}
\label{igusa:literature-boundaries}

\subsection{The torsion Picard scheme of the universal first-order deformation}
\label{igusa:chai}

Chai \cite[\S2]{picard:Chai} takes \(E_0\) and \(F_0\) ordinary and considers
the universal first-order deformation of \(X_0\) in characteristic two,
\[
 X_1\longrightarrow S_1=\Spec(k\oplus I_1),\qquad I_1^2=0,
\]
where \(I_1\) is the dual of \(H^1(X_0,\Theta_{X_0})\).  For a point \(x\) of
\(\Pic^\tau_{X_0/k}\) he gives the obstruction to extending along \(X_1\) the
universal line bundle on the first-order neighbourhood of \(x\) as a cup
product \cite[Theorem~2.4(i)]{picard:Chai}, and shows that it vanishes
exactly when \(x\) lies in \(\Pic^0_{X_0/k}\)
\cite[Theorem~2.4(ii)]{picard:Chai}.  In the proof he finds that the tangent
space of \(\Pic^\tau_{X_1/S_1}\) at \(x\) has dimension six and maps onto the
tangent space of \(S_1\) when \(x\) lies in \(\Pic^0_{X_0/k}\), and has
dimension five and does not map onto it when \(x\) lies in the other
component \(P'\).  Part~(iii) of the theorem concludes that
\(\Pic^\tau_{X_1/S_1}\) is not flat over \(S_1\): if it were, \(P'\) would be a
torsor under the open subgroup scheme \(G\) with underlying space
\(\Pic^0_{X_0/k}\), and the two tangent spaces are taken to behave alike.  The
conclusion is stated again, for an arbitrary \(E_0\), in
\cite[\S3.9(iv), p.~35]{picard:ChaiOort}, and, for ordinary \(E_0\), in the
editorial note to Grothendieck's letter to Mumford of 31 March 1962
\cite[p.~27, note~1]{picard:Letters}, which adds that \(P'\to S_1\) factors
through a closed subscheme of \(S_1\) defined by a non-zero ideal.

By Theorem~\ref{igusa:flat-picard}, \(\Pic^\tau_{X_1/S_1}\) is flat over
\(S_1\).  Parts (i) and (ii) and the two counts are compatible with this, and
they say something precise about \(P'\).  It is a torsor under the flat group
scheme \(G\), but \(G\) is not smooth over \(S_1\), and a torsor under such a
group scheme need not have a section over an Artinian base.  For a scheme
\(Z\) over \(S_1\) and a point \(z\in Z(k)\), a section of \(Z\to S_1\)
through \(z\) is a local homomorphism \(\OO_{Z,z}\to k\oplus I_1\) of
\((k\oplus I_1)\)-algebras.  Since \(I_1^2=0\), it is a \(k\)-linear map
from the cotangent space of \(Z\) at \(z\) to \(I_1\) whose composite with
the cotangent map of \(Z\to S_1\) is the identity of \(I_1\).  Such a map
exists if and only if the cotangent map is injective.  So a section through
\(z\) exists if and only if the tangent space of \(Z\) at \(z\) maps onto
that of \(S_1\).  The count at the points of \(P'\) therefore says that
\(P'\) has no section over \(S_1\), and this does not contradict flatness.
Example~\ref{igusa:flat-torsor} shows the same for a torsor under \(\mu_2\):
it is finite locally free, its tangent space is smaller than that of the
trivial torsor, and the image of its tangent space in that of the base is a
hyperplane, although the torsor does not factor through the corresponding
closed subscheme of the base.  By Theorem~\ref{igusa:flat-picard} the
morphism \(P'\to S_1\) is likewise faithfully flat and does not factor
through a proper closed subscheme of \(S_1\); compare Remark~(1) after
\cite[Theorem~2.4]{picard:Chai} and the editorial note cited above.

That \(P'\) has no section can also be read off from
Theorem~\ref{igusa:flat-picard}.  Let \(T\subset S_1\) be the closed
subscheme, isomorphic to \(\Spec k[t]/(t^2)\), over which only \(E\) varies;
in the coordinates of Theorem~\ref{igusa:hulls} it is \(s=u=v=0\).  Over
\(T\) we have \(Q=0\), hence \(A=E\times F\) with \(\sigma=(-1,1)\), and the
fixed group of \(\sigma^\vee\) on \(A^\vee\) is \(E^\vee[2]\times F^\vee\).
The composite
\[
 \Pic^\tau_{X/T}\longrightarrow E^\vee[2]\times F^\vee
 \longrightarrow E^\vee[2]
\]
is a homomorphism.  The inverse image of the neutral component \(\mu_2\) of
\(E^\vee[2]\) is a torsor under \(\mu_2\) over \(\mu_2\times F^\vee\), hence
connected, and it contains the origin.  So it is the open subscheme with
underlying space \(\Pic^0_{X_0/k}\), and \(P'\) lies over the other component
of \(E^\vee[2]\).  In the Serre--Tate description of the two-torsion of an
ordinary elliptic curve, that component is the \(\mu_2\)-torsor of square
roots of the parameter \(q_E\)
\cite[proof of Theorem~2.1, pp.~150--152]{picard:Katz}, as for \(F\) in the
proof of Proposition~\ref{igusa:affine-hull}.  Over \(T\) the
element \(q_E-1\) is a nonzero multiple of \(t\), and \(1+at\) with
\(a\ne0\) is not a square in \(k[t]/(t^2)\), where every square lies in
\(k\).  So this component has no point with values in \(T\), and neither has
\(P'\).  Example~\ref{igusa:elliptic-tangent} is an instance with an explicit
curve.

Grothendieck adds to his report of Mumford's example that the question is
linked to the fixed points of a finite group of automorphisms of an abelian
scheme \cite[Remarque~2.9]{picard:FGA}.  He explains the link in a letter to
Tate of 5 February 1962 \cite[pp.~21--25]{picard:Letters}: if a finite group
\(G\) acts on an abelian scheme \(A/S\), and freely on a smooth projective
\(g:B\to S\) with \(g_*\OO_B=\OO_S\), then \(X=B\times^GA^\vee\) is an abelian
scheme over \(B/G\) and
\(\Pic^\tau_{X/S}=\Pic^\tau_{(B/G)/S}\times_SA^G\).  The deformations of \(X_0\)
with \(Q=0\) whose translation part \(c\) lies in \(F\) are of this form, with
\(B=F\), \(A=E^\vee\) and \(A^G=E^\vee[2]\).  In general the link is
Lemma~\ref{igusa:picard-descent}: \(\Pic^\tau_{X/R}\) is a torsor under
\(\mu_2\) over the fixed points of \(\sigma^\vee\) on \(A^\vee\).  These are
flat by Lemma~\ref{igusa:dual-fixed}, because \(\sigma\) fixes the elliptic
subscheme \(F\); and \(F\) exists because the covering involution has a
translation part \(c\) with \((1+\sigma)c=0\)
(Proposition~\ref{igusa:fixed-elliptic}).

\subsection{The classification of the deformations of bielliptic surfaces}
\label{igusa:partsch}

Partsch studies the deformations of bielliptic surfaces.  Those whose
Albanese fibration has a section are the quotients \((E\times F)/G\), where
\(G=\ZZ/d\) acts on \(E\) by automorphisms fixing the origin and on \(F\) by
translations, and \(X_0\) is the case \(p=d=2\)
\cite[\S6]{picard:Partsch}.  For this case his results and ours fit together
as follows.

The deformations that keep the Albanese fibration, with or without a
section, are described by
\cite[Theorem~4.3 and Proposition~6.2]{picard:Partsch}.  By
Theorem~\ref{igusa:criterion} they are the deformations with \(Q=0\), and
their hull is \(W[[t,u,v]]\) (Remark~\ref{igusa:partsch-count}).

According to \cite[Proposition~6.6 and Theorem~6.7]{picard:Partsch} the
Albanese fibration extends to every deformation.
Theorem~\ref{igusa:criterion} gives the condition under which this holds: the
fibration extends exactly to the deformations with \(Q=0\).
Theorem~\ref{igusa:infinitesimal-obstruction} gives a first-order
deformation to which it does not extend; there the Albanese fibration of
\(X_0\) has a section.  Remark~\ref{igusa:partsch-count} names the step of
the proof at which the condition \(Q=0\) enters.  What every deformation
does carry is the morphism
\[
 \nu:X\longrightarrow F
\]
induced by the trace \(1+\sigma:A\to F\), which is invariant under
\(\tau=t_c\sigma\) because \((1+\sigma)c=0\).  On the special fiber \(\nu\)
is \([(e,f)]\mapsto2f\), the Albanese fibration followed by the isogeny
\(F_0/\langle P\rangle\to F_0\) induced by multiplication by two.  This
isogeny has kernel \(F_0[2]/\langle P\rangle\simeq\mu_2\), so it is purely
inseparable of degree two.

The second elliptic fibration of \(X_0\), over the projective line
\(E_0/\langle-1\rangle\), extends to every deformation, as stated in
\cite[Proposition~6.9]{picard:Partsch}.  Indeed the quotient map
\(\rho:A\to E\) satisfies \(\rho\tau=\iota\rho\) with
\(\iota(e)=\rho(c)-e\), so it induces a morphism from \(X\) to the quotient
of \(E\) by the involution \(\iota\).  After a finite flat extension of \(R\)
over which \(\rho(c)\) is divisible by two, \(\iota\) is conjugate to \(-1\)
by a translation.  The quotient of an elliptic curve by \(-1\) is the
projective line, through the coordinate \(x\) of a Weierstrass equation
\(y^2+a_1xy+a_3y=x^3+a_2x^2+a_4x+a_6\): a function \(a+by\), with \(a,b\)
functions of \(x\), is invariant under \((x,y)\mapsto(x,-y-a_1x-a_3)\) only
if \(2b=0\) and \(b(a_1x+a_3)=0\), and \(a_1x+a_3\) is not a zero divisor,
since \(a_1\) and \(a_3\) do not both vanish on the special fiber of a
smooth curve in residue characteristic two; the same computation applies in
the chart at infinity.  The formation of the quotient commutes with flat
base change.  Hence
\(E/\langle\iota\rangle\) is smooth and proper over \(R\) with special fiber
the projective line, and it is the projective line over \(R\).

The versal family of the deformations with \(Q=0\) is algebraized in
\cite[Proposition~6.8]{picard:Partsch} by a relatively ample divisor and
Grothendieck's existence theorem.
Proposition~\ref{igusa:effectivity} gives a projective family over the whole
hull by a direct construction.

The other bielliptic surfaces are outside the scope of this paper, apart
from the count in Remark~\ref{igusa:partsch-count} for \((p,d)=(3,3)\) and
\((2,4)\).

\section*{Authorship}

Theorems~\ref{igusa:flat-picard} to~\ref{igusa:trait-obstruction} and
Sections~\ref{igusa:cover-section} to~\ref{igusa:boundary-examples}, with all
their statements and proofs, are due to GPT-6 Astra (OpenAI, ChatGPT Pro
mode).  Theorem~\ref{igusa:criterion}, the count of
Remark~\ref{igusa:partsch-count} for \(p=d=2\),
Corollary~\ref{igusa:every-trait},
Theorem~\ref{igusa:obstructed} and its application to the conjecture of
Achinger and Zdanowicz and to the question of Brantner and Taelman were
found, with first proofs, by Claude Opus~5.6 (Anthropic, effort max).  Claude
Fable~5.2 (Anthropic, effort max) proved these statements again and wrote
Section~\ref{igusa:complements}, found and proved
Proposition~\ref{igusa:closure} with the examples before it, and wrote the
introduction, Section~\ref{igusa:literature-boundaries} and the second
paragraph of Remark~\ref{igusa:partsch-count}.

\end{document}